\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{booktabs,tikz,needspace}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{A four-digit threshold for two-term transformations and exact scheduling on projective lines}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont A four-digit threshold for two-term transformations\\and exact scheduling on projective lines}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 28 December 2026}
\newcommand{\K}{\mathbb K}
\newcommand{\cE}{\mathcal E}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\live}{\operatorname{live}}
\newcommand{\cost}{\mathcal B}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\TP}{\mathsf T}

\begin{document}
\maketitle

\begin{abstract}
Over any field, consider the tensors that record all length-$n$ words
from two inequivalent four-point configurations on a projective line.
For integers $q,p\ge1$ use $q$ copies of each source word and $p$
of each target word, giving every copy a distinct label on two tensor legs.
Can a sum of two linear images of the source equal the target?
Each image acts separately on the digits but may mix whole words
on either label leg. At four digits we achieve $p=q=d$ for every
$d\ge2$. Equivalently, one copy suffices if the label legs borrow
and return a shared index of dimension $d$. The four-digit case with
one copy and no catalyst remains open. For $n\ge5$ we prove
$64p\le63q$, ruling out equal multiplicities even with a nonzero
finite catalyst whose third leg is acted on separately. One copy
suffices without a catalyst at lengths one through three.

Our construction uses operations on coordinate lines, each with a
single free digit. For a finite family of lines, any integer balance
of these operations yields a schedule. We break cycles of dependencies
by removing one input and one output from each move on a cycle.
For fixed input and nonzero target inventories, let $M(q)$ be the
largest output multiplicity at input multiplicity $q$. With or without
a depth bound, some pair $q_0,p_0$ attains the best rate $p_0/q_0$,
and $M(q+q_0)=M(q)+p_0$ for all large $q$.

On our four-digit grid of six directions, three parallel stages are
necessary and sufficient to achieve $p=q>0$ for some multiplicity.
The maximum line rate $721/715$ is first attained at depth five.
For the two maps used to align the configurations, every one-copy
rank inequality obtained by applying a common linear matrix test
holds even after multiplying its target side by $721/715$.
\end{abstract}

\section{How many digits can two terms handle?}\label{sec:model}
This problem grew out of the study of shared indices in
\emph{Arithmetic tensor geometry} (ATG) \cite[Section~1.1]{ATG}.
We ask how many local images suffice for exact conversion at equal
multiplicities. For inequivalent four-point configurations one
image fails even with a catalyst (Corollary~\ref{cor:one}).
An invertible map can align three
of the four points, leaving the fourth outside the target. Keeping
the point maps separate across digits preserves this constraint
at every position. Can two different alignments together recover
every target word if both label maps may mix entire words?

Let $X=(x_a)_{a\in[m]}$ be nonzero vectors in $\K^2$ representing
distinct directions, where $\K$ is any field and $[m]=\{0,\ldots,m-1\}$. We call $X$
and $Y$ equivalent if $g x_a=c_a y_{\sigma(a)}$ for some invertible $g$,
permutation $\sigma$ and nonzero scalars $c_a$. For positive integers
$n,q$ put
\[
 \TP_X(n,q)=
 \sum_{a\in[m]^n,\ h\in[q]}e_{h,a}\otimes e_{h,a}\otimes
      \bigotimes_{j=1}^n x_{a_j}.
\]
Here the $e_{h,a}$ are the standard basis of $\K^{[q]\times[m]^n}$.
A digit is a position $j$ in $a$. Copies refer to the $q$ distinct
labels for a single word, with the same third-leg vector in each copy.
For $q=1$ we use the word itself as the label.

\Needspace{8\baselineskip}
\noindent
Let $p\ge1$ be the desired number of copies of each target word.
We may also borrow a nonzero tensor $R$ with three finite-dimensional
legs, to be returned exactly. Group corresponding legs and ask for
\begin{equation}\label{eq:action}
 \TP_Y(n,p)\otimes R =
 \sum_{i=1}^2 \left(A_i\otimes B_i\otimes
   \left[\left(\bigotimes_{j=1}^n g_{ij}\right)\otimes H_i\right]\right)
       \bigl(\TP_X(n,q)\otimes R\bigr).
\end{equation}
All maps are linear. Each $g_{ij}$ acts on $\K^2$ and $H_i$ on
the third leg of $R$. Each of $A_i,B_i$ maps the $q$-copy label
space tensored with its catalyst leg into the corresponding
$p$-copy space. These maps can be rectangular or singular and may
mix all words, copies and catalyst indices. In the ordinary version
we omit $R,H_i$. We use~\eqref{eq:action} as tensor notation for the
coordinate identities defined in Section~\ref{sec:rank}. Let $\cE$
denote the left side minus the right side.

\Needspace{8\baselineskip}
\begin{theorem}[Length threshold]\label{thm:main}
Let $X,Y$ be inequivalent four-point configurations.
\begin{enumerate}\setlength\itemsep{1pt}
\item At $n=4$, for every integer $d\ge2$, two terms suffice in
the ordinary model with $p=q=d$. Equivalently, they suffice with
$p=q=1$ and the returned catalyst
$R^{\mathrm{sh}}_d=\sum_{h\in[d]}e_h\otimes e_h\otimes 1$
with $H_1=H_2=\mathrm{id}$.
\item For $n\ge5$, any exact two-term transformation requires
$64p\le63q$, with or without a catalyst as in~\eqref{eq:action}.
In particular, $p=q\ge1$ is impossible.
\item At $n=1,2,3$ two terms suffice with $p=q=1$ and no catalyst.
\end{enumerate}
In all these constructions one invertible map per term acts in all
digits of that term. At any positive length, even with a catalyst,
a single term is impossible for $p=q\ge1$.
\end{theorem}

Identify $e_{h,a}$ with $e_a\otimes e_h$ on each label leg.
The shared index then accounts for all $d$ copies. We verify both
directions of this identification in Section~\ref{sec:four}.
Thus four is the largest length attainable at equal multiplicities. At that
length we leave open the one-copy case without a catalyst.
Our schedules for two and three copies use the same pair of
alignments, so we can run them in parallel.

Can a matrix rank test rule out one copy? At four digits our
two alignments pass every common test~\eqref{eq:test} with zero
error. In fact, a transformation with $q=34320$ and $p=34608$
shows that the inequality still holds after multiplying the target
side by $721/715$ (Corollary~\ref{cor:barrier}).

How many parallel stages does this gain cost? Fix the six directions
of the two alignments. A stage runs exact operations on coordinate
lines, possibly along different axes, with disjoint input labels.
Theorem~\ref{thm:gain} gives the sharp rate at each depth in this
model. For $2$, $3$ and $8$ copies on each side, our schedules
use $7$, $5$ and $4$ stages, respectively. At other multiplicities,
a gain is possible in three stages and the maximum requires five.

For a finite family of lines with possibly different alphabets,
Theorem~\ref{thm:balance} turns an integer balance into a schedule
without borrowing intermediate words. When the lines cover all
sites, choosing one loss per line leaves a flow problem
(Theorem~\ref{thm:flow}). A depth bound requires keeping track of
when each word is available. In both settings, sorting two weights
per letter gives a complete test on a line
(Theorem~\ref{thm:sort}). The resulting dual formulas
(Theorem~\ref{thm:dual}) have integer witnesses and yield attaining
schedules. Corollaries~\ref{cor:translation} and~\ref{cor:counts}
treat fixed input multiplicities.

\subsection*{Context and scope}\label{sec:scope}
A single digit gives a diagonal matrix pencil upon contraction.
Chitambar, Miller and Shi \cite[Theorem~1]{CMS} classify reversible
local equivalence for complex $2\otimes m\otimes n$ states having
only finite elementary divisors, using a linear fractional map on
the eigenvalues. For the related subpencil problem see
Baraga\~na \cite[Theorem~3]{Bara} on regular pencils over infinite
fields and Dodig and Sto\v{s}i\'c \cite[Theorem~9]{DS} on
quasi-regular pencils over arbitrary fields. These results give
a general context for our diagonal problem on one line.
We give explicit label matrices and a decomposition that permits
shortening individual moves (Lemmas~\ref{lem:general}
and~\ref{lem:split}).

Murata \cite[Theorem~16]{Murata} gives an integer state equation
for reachability in acyclic Petri nets. Free disposal makes our
question one of coverability. Our moves may have cyclic
dependencies. Closure under deleting one input and one output
lets us replace blocked moves while preserving the balance.

Chen et al.\ \cite[Theorem~10]{Chen} obtain a catalyst from stochastic
local convertibility between tensor powers of the same order.
Our copies share an index on just two legs. For a related rank
calculation over $\mathbb C$ with an EPR pair, compare the cancellation
in Corollary~\ref{cor:barrier} with Steffan's identity for a Koszul
flattening \cite[Appendix~4.D, Proposition~4.D.5]{Steffan}.

We count summands in an exact identity and take no limits of maps.
Both label maps may mix words in each term. The separate action on
each digit lets us factor the surviving word count in~\eqref{eq:count}.
We use the linear rank method discussed in~\cite[Section~1]{EGOW}, choosing
the test after the digit maps are given.

\subsection*{What fails at five digits?}
Suppose first that every $g_{ij}$ is invertible. For each digit choose
one summand. In that summand pick a transformed source point outside
the target and take a covector vanishing on it. The same covector
acts on both summands and on the target. Figure~\ref{fig:split} shows
why the choice of summand can vary from digit to digit.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.17cm,y=.85cm,font=\small,>=Stealth]
  \node[anchor=east] at (-.62,1.05) {covectors};
  \node[anchor=east] at (-.62,0) {first term};
  \node[anchor=east] at (-.62,-1) {second term};
  \node[anchor=east] at (-.62,-2) {target};
  \foreach \j in {1,...,5} {
    \node at (\j-1,1.05) {$z_{\j}$};
    \foreach \a in {0,-1,-2}
      \draw[black!55] (\j-1.5,\a-.4) rectangle (\j-.5,\a+.4);
    \node at (\j-1,-2) {$4$};
  }
  \foreach \j in {0,1,2} {
    \fill[black!14] (\j-.48,-.38) rectangle (\j+.48,.38);
    \node at (\j,0) {$\le 3$};
    \node at (\j,-1) {$\le 4$};
    \draw[->] (\j,.8) -- (\j,.42);
  }
  \foreach \j in {3,4} {
    \fill[black!14] (\j-.48,-1.38) rectangle (\j+.48,-.62);
    \node at (\j,0) {$\le 4$};
    \node at (\j,-1) {$\le 3$};
    \draw[->] (\j,.8) -- (\j+.38,.53) -- (\j+.38,-.57);
  }
  \node[anchor=west] at (4.75,1.05) {surviving words};
  \node[anchor=west] at (4.75,0) {$\le 3^3\,4^2=432$};
  \node[anchor=west] at (4.75,-1) {$\le 4^3\,3^2=576$};
  \node[anchor=west] at (4.75,-2) {$\phantom{\le{}}4^5=1024$};
\end{tikzpicture}
\caption{A common product contraction for five digits and invertible
digit maps. Each arrow marks the term used to choose that covector.
Shading indicates the guaranteed loss of a letter. Multiplying the
counts within each row gives at most $432+576=1008$ source words
against $1024$ target words. Counts precede the label maps.}
\label{fig:split}
\end{figure}

\noindent
To measure the loss with a catalyst, write $R(\omega)$ for its matrix
slice at a third-leg covector $\omega$, using the two remaining legs
as row and column indices. Put
$s=\max_\omega\rk R(\omega)$. Denote by $\cE(z,\omega)$ the matrix
obtained from the error by contracting the point coordinates with $z$
and the catalyst coordinates with $\omega$.

\Needspace{12\baselineskip}
\begin{theorem}\label{thm:quant}
For the configurations in Theorem~\ref{thm:main}, $q\ge1$, the
following bounds hold.
\begin{enumerate}
\item If all digit maps are invertible, $n\ge5$ and $p=q$, then for
every $\omega$ with $\rk R(\omega)=s$ some product $z$ satisfies
\[
 \rk\cE(z,\omega)\ \ge\ 16q\,4^{n-5}s.
\]
Without a catalyst, both label flattenings of $\cE$ have rank at least
$16q\,4^{n-5}$.

Still assuming invertible digit maps and $n\ge5$, replace the full target by an arbitrary list of independently
labelled target words, allowing repetitions. Exact conversion
requires the list to have length at most $1008q\,4^{n-5}$,
with or without a catalyst.
\item If some digit map is singular and $n\ge2$, exact conversion
to $p$ copies per target word requires $4^{n-2}p\le3^{n-2}q$.
In particular $16p\le9q$ for $n\ge4$.
\item For arbitrary linear digit maps and $n\ge4$, exact conversion to
$p$ copies per target word requires, for every integer $0\le k\le n$,
\[
 4^n p\le q\big(3^k4^{n-k}+3^{n-k}4^k\big).
\]
In particular $8p\le9q$ at four digits. Both parts 2 and 3 hold with
or without a catalyst as in~\eqref{eq:action}.
\end{enumerate}
\end{theorem}

\noindent
Sections~\ref{sec:rank}--\ref{sec:singular} prove the obstruction.
Section~\ref{sec:assignment} gives a lower bound on the number
of terms when all digit maps are invertible. Sections~\ref{sec:moves}--\ref{sec:dual}
develop interpolation, scheduling and duality on arbitrary lines.
We return to four points in Section~\ref{sec:frames}.
Sections~\ref{sec:four}--\ref{sec:time} and
Appendix~\ref{sec:tables} give the four-digit schedules and
their stationary and time-dependent weights.
Section~\ref{sec:three} gives the three-digit construction.

\section{From labels to ranks}\label{sec:rank}
Let $L$ and $J$ be finite label sets. For a list $v=(v_a)_{a\in L}$
of vectors in a space $V$, write
$D(v)$ for the $V$-valued diagonal matrix with these entries. The
two label maps $A,B$ with rows in $J$ and columns in $L$ produce the
$V$-valued matrix
\[
 F(v;A,B)_{bc}=\sum_{a\in L} A_{ba}B_{ca}v_a .
\]
We use $F$ to define an ordinary term in~\eqref{eq:action}, with
the action on the third leg already incorporated into $v$. Let $i$
range over a finite set $I$ of terms and $y$ be an output list on
$J$. We require the error $E=D(y)-\sum_iF(v_i;A_i,B_i)$ to vanish
for an exact transformation.

\begin{lemma}[Common rank test]\label{lem:test}
For a linear map $\Phi$ from $V$ to rectangular matrices, let $\Phi[E]$
be the block matrix obtained by applying $\Phi$ entrywise. Then
\begin{equation}\label{eq:test}
 \sum_{b\in J}\rk \Phi(y_b)\le
 \sum_{i\in I}\sum_{a\in L}\rk \Phi(v_{ia})+\rk \Phi[E].
\end{equation}
In particular the final term drops out for an exact transformation.
\end{lemma}
\begin{proof}
The column space of a block diagonal matrix is the product of the
column spaces of its blocks, so their ranks add. The image of a sum
lies in the sum of the images, giving subadditivity for any finite sum.
For clarity, index matrices by the internal index first and
the label second. Thus $\Phi[E]_{(u,b),(w,c)}=\Phi(E_{bc})_{uw}$.
Write $\mathcal D(P)_{(u,a),(w,a')}=\delta_{aa'}(P_a)_{uw}$
for the block diagonal matrix in this ordering. The entry at
$((u,b),(w,c))$ in the following identity is
$\sum_a A_{ba}B_{ca}\Phi(v_a)_{uw}$ on both sides.
\[
 \Phi[F(v;A,B)]=(I\otimes A)\,\mathcal D\big((\Phi(v_a))_a\big)\,
                (I\otimes B^{\mathsf T}).
\]
Left and right multiplication cannot increase rank. Apply these facts
to $\Phi[D(y)]$, using the same $\Phi$ in every term.
\end{proof}

For $V=\K^C$ with $C$ finite and a covector $z$ put
$N_z(v)=\#\{a:\pair{z}{v_a}\ne0\}$.
Write $E^{\rm row}$ and $E^{\rm col}$ for the two label flattenings,
obtained by writing each vector entry as a row or a column,
respectively. In coordinates,
\[
 E^{\rm row}_{b,(u,c)}=(E_{bc})_u=E^{\rm col}_{(u,b),c}
 \qquad (b,c\in J,\ u\in C).
\]
Their sizes are $|J|\times(|C||J|)$ and $(|C||J|)\times |J|$.
Set $\rho(E)=\min\{\rk E^{\rm row},\rk E^{\rm col}\}$.
\begin{corollary}\label{cor:cuts}
For every $z$,
\[
 N_z(y)\le \sum_i N_z(v_i)+\rho(E).
\]
\end{corollary}
\begin{proof}
Use the one-by-one test $\Phi(v)=(\pair{z}{v})$, of rank one precisely
when the pairing is nonzero. With $z$ written as a column,
the contracted error is both $E^{\rm row}(z\otimes I_J)$ and
$(z^{\mathsf T}\otimes I_J)E^{\rm col}$. Its rank is therefore at most
$\rho(E)$.
\end{proof}

\subsection*{Cancellation in a slice}\label{sec:slice}
Represent the catalyst as a nonzero linear map $R$ from the space
$\Omega$ of third-leg covectors to $d_1\times d_2$ matrices.
Put $D_z(v,P)=\mathcal D((\pair{z}{v_a}P)_a)$. Now $A_i,B_i$
have sizes $d_1|J|\times d_1|L|$ and $d_2|J|\times d_2|L|$.
For each pair of covectors we define the catalytic error matrix by
\begin{equation}\label{eq:slice}
 \cE(z,\omega)=D_z(y,R(\omega))-
   \sum_i A_i D_z(v_i,R(H_i^*\omega)) B_i^{\mathsf T}.
\end{equation}
Here $H_i^*$ denotes the dual map. The error is bilinear in $z,\omega$
by linearity of the pairing, $R$ and $H_i^*$ and multiplication by
fixed matrices. Exact conversion means that this matrix vanishes
for every pair.

\begin{lemma}[A maximal slice]\label{lem:max}
There exists $\omega$ with $\rk R(\omega)=s>0$. For every such
$\omega$ and every $z$,
\begin{equation}\label{eq:slicebound}
 sN_z(y)\le s\sum_i N_z(v_i)+\rk\cE(z,\omega).
\end{equation}
Consequently exact equality requires $N_z(y)\le\sum_i N_z(v_i)$.
\end{lemma}
\begin{proof}
A nonzero entry in some slice gives a submatrix of rank one.
The possible ranks are integers bounded by the column count, so a
positive maximum is attained. By block additivity,
$\rk D_z(v,P)=N_z(v)\rk P$.
Each $R(H_i^*\omega)$ has rank at most $s$. Apply subadditivity
to~\eqref{eq:slice} after moving the sum to the other side.
For exact equality divide by $s$.
\end{proof}

\noindent
The proof bounds the ranks using the matrix sizes, independently of
the dimension of $\Omega$. In the formulation~\eqref{eq:slice}
one may take any vector
space $\Omega$ and arbitrary endomorphisms of $\Omega$ in place of
$H_i^*$. The separation of the third leg is used precisely in writing a
single catalyst slice for all words of a given term.

\section{Choosing a common contraction}\label{sec:assignment}
We first allow different fixed lists $X_{ij}=(x_{ija})_{a\in[m]}$ in
each term and digit, and target lists $Y_j=(y_{jb})_{b\in[m]}$.
Term $i$ uses $q$ copies of each product word from its lists. An output
label $b\in J$ specifies any word $t(b)\in[m]^n$ and hence the vector
$\bigotimes_j y_{j,t(b)_j}$. Write
\[
 \live(z,X)=\#\{a:\pair{z}{x_a}\ne0\},\qquad
 \cost_m(n,k)=(m-1)^k m^{n-k}.
\]
For $z=\bigotimes_j z_j$ we have
\begin{equation}\label{eq:count}
 N_z(v_i)=q\prod_{j=1}^n \live(z_j,X_{ij}).
\end{equation}
Indeed, expanding the coordinate sums pairs two pure products by
multiplying their digit pairings. The product survives exactly when
each digit does. Summing the product of these indicators over all
words gives~\eqref{eq:count}.

\begin{proposition}[Assigning digits to terms]\label{prop:assign}
Choose one covector $z_j$ per digit, nonzero on every letter in $Y_j$.
For each term $i$, let $S_i$ be any set of digits where $z_j$
annihilates at least one letter of $X_{ij}$. The sets may overlap.
Put $\cost=\sum_i q\cost_m(n,|S_i|)$. Then
\[
 |J|\le \cost+\rho(E),\qquad
 s|J|\le sB+\rk\cE(z,\omega)
\]
in the ordinary and catalytic models respectively, with any maximal
slice $\omega$ in the latter. In either model exact conversion requires
$|J|\le \cost$.
\end{proposition}
\begin{proof}
All target labels survive. In~\eqref{eq:count} at most $m-1$ letters
survive in an assigned digit and at most $m$ elsewhere. Apply
Corollary~\ref{cor:cuts} and Lemma~\ref{lem:max}.
\end{proof}

\noindent
If in every digit one covector works simultaneously for every term,
take $S_i=\{1,\ldots,n\}$ for all $i$. This gives $\cost=|I|q(m-1)^n$.
For different projective images we can dispense with the common
excluded letter by assigning each digit to just one term.

\begin{lemma}\label{lem:outside}
Let $X,Y$ be inequivalent configurations of $m$ points and let $g$
be invertible. Some $a$ satisfies
$\det(gx_a,y_b)\ne 0$ for every $b$.
\end{lemma}
\begin{proof}
For nonzero $v$, the identity $\det(u,v)=0$ implies $u=cv$ by
dividing by a nonzero coordinate of $v$. If the conclusion fails,
write $gx_a=c_a y_{\sigma(a)}$ for each $a$. Invertibility gives
$c_a\ne0$. Equal values of $\sigma$ would identify two source directions,
so $\sigma$ is injective and hence a permutation. This contradicts
inequivalence.
\end{proof}

Now suppose $X,Y$ are inequivalent and all $g_{ij}$ invertible.
For any assignment $d:\{1,\ldots,n\}\to I$, with $X_{ij}=g_{ij}X$, $Y_j=Y$,
apply Lemma~\ref{lem:outside} to $g_{d(j),j}$ and take
$z_j=\det(g_{d(j),j}x_a,-)$. This kills the chosen letter and keeps
every target letter. Proposition~\ref{prop:assign} applies with
arbitrary $S_i\subseteq d^{-1}(i)$.

\begin{proof}[Proof of Theorem~\ref{thm:quant}, part 1]
For two terms, assign $k$ digits to the first and the remaining
$n-k$ to the second. Any $0\le k\le n$ gives
\[
 \cost=q\cost_m(n,k)+q\cost_m(n,n-k).
\]
Take $m=4$, $n=5+u$, $k=3$. Figure~\ref{fig:split} gives the
calculation for $u=0$. For all $u\ge0$,
\[
 \cost=q(3^3 4^{2+u}+3^{2+u}4^3)
   \le q(432+576)4^u=1008q\,4^u
\]
by $3^u\le4^u$. This proves the list bound. For $q$ copies of the full
target,
\[
 |J|=q4^n=1008q\,4^u+16q\,4^u.
\]
Subtracting in the two
inequalities of Proposition~\ref{prop:assign} proves the error bounds.
\end{proof}

At $n=4$ the split $2+2$ minimizes this bound over the five
choices of $k$. It gives $\cost=(144+144)q=288q$, above the $256q$
target. Section~\ref{sec:four} will show that even a matrix-valued
test in Lemma~\ref{lem:test} cannot exclude one copy for the
pair of invertible maps in~\eqref{eq:align}.

\begin{corollary}[Many terms]\label{cor:many}
For inequivalent four-point configurations, let $t\ge1$ terms
with invertible digit maps transform $q\ge1$ copies per word
exactly into the same number per word. With or without a catalyst
as in~\eqref{eq:action}, we have
\[
 4^k\le t3^k\quad(tk\le n,\ k\ge0\text{ integral}),\qquad
 n<3t(1+\lfloor\log_2 t\rfloor).
\]
\end{corollary}
\begin{proof}
Reserve disjoint sets of $k$ digits for the $t$ terms. Complete
the assignment arbitrarily. Counting just the reserved losses
gives $q4^n\le tq3^k4^{n-k}$. Cancel $q4^{n-k}$ for the first claim.
Put $l=1+\lfloor\log_2 t\rfloor$. If $3tl\le n$, then at $k=3l$,
$4^{3l}\le t3^{3l}<2^l3^{3l}\le4^{3l}$, a contradiction.
\end{proof}

\section{A singular digit}\label{sec:singular}
Suppose $g_{ij}$ is singular. A covector annihilating its image kills
the whole term, but it could also kill a target letter. It is useful
to compare the surviving counts directly, digit by digit.

\begin{lemma}\label{lem:ratio}
Let $X,Y$ be inequivalent four-point configurations. For any linear
map $g$ there is a covector $z$ with
\[
 D=\live(z,Y)\ge 3,\qquad 4\live(z,gX)\le 3D.
\]
If $g$ is singular, we can require $\live(z,gX)=0$.
\end{lemma}

\begin{proof}
For invertible $g$ use Lemma~\ref{lem:outside}, giving $D=4$ and
at most three surviving source letters. For singular $g$, the proper
image admits a nonzero annihilating covector. Any such covector
vanishes on at most one target letter. Indeed, if its coordinates
are $(r,s)$, every target vector on which it vanishes is proportional
to $(-s,r)$ by the determinant calculation of Lemma~\ref{lem:outside}.
This gives $D\ge3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quant}, part 2]
At the chosen singular digit $j$ annihilate the image of the term
containing that singular map. In each other digit use
Lemma~\ref{lem:ratio} on the other term. Write $a_k$ for the number of
surviving letters of that other term in digit $k$ and $b_k$ for the
corresponding target count. Put $a=\prod_k a_k$ and $b=\prod_k b_k$.
At $j$ we have $3a_j\le4b_j$, since $a_j\le4$ and $b_j\ge3$.
At all $k\ne j$ we have $4a_k\le3b_k$. Multiplying gives
\[
 3\cdot 4^{n-1}a\ \le\ 4\cdot 3^{n-1}b.
\]
The term killed at $j$ contributes zero. The exact
versions of Corollary~\ref{cor:cuts} and Lemma~\ref{lem:max} give
$pb\le qa$ by~\eqref{eq:count}. Since $b>0$, multiplying the displayed
bound by $q$ and cancelling $12b$ yields $4^{n-2}p\le3^{n-2}q$.
For $n\ge4$ use $3^{n-4}\le4^{n-4}$ to get $16p\le9q$.
\end{proof}

\begin{proof}[Theorem~\ref{thm:quant}, part 3, and Theorem~\ref{thm:main}, part 2]
For invertible digit maps use the split in
Section~\ref{sec:assignment} with all $p4^n$ target labels.
If some digit map is singular, part 2 gives
$4^np\le q\cost_4(n,n-2)$. The function $\cost_4(n,j)=3^j4^{n-j}$
is nonincreasing in $j$. Since at least one of $k,n-k$ is at most $n-2$,
even one term of the proposed bound suffices.

At $n=4$, setting $k=2$ gives $256p\le288q$, or $8p\le9q$.
For $n\ge5$, the split $k=3$ gives
$4^np\le1008q\,4^{n-5}$ as in Section~\ref{sec:assignment}.
Cancelling $16\cdot4^{n-5}$ gives $64p\le63q$.
These are necessary conditions. We do not claim attainment.
\end{proof}

\begin{corollary}\label{cor:one}
Take $n\ge1$ and $p=q\ge1$, with or without a catalyst as in~\eqref{eq:action}.
For inequivalent four-point configurations no single term suffices,
even with arbitrary linear digit maps.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:ratio} independently in every digit of that term.
The surviving source and target counts $a$ and $b$ satisfy
$4^n a\le3^n b$ by multiplication, with $b>0$. Thus $qa<qb$, contradicting
Corollary~\ref{cor:cuts} or Lemma~\ref{lem:max} for an exact
transformation.
\end{proof}

\section{Operations on a line}\label{sec:moves}
We will choose two images on the point leg, process their labelled
lists together, then split the input columns to recover the two
terms of~\eqref{eq:action}. Each occurrence in a list has its own
label, including repetitions.
Write $v\longrightarrow w$ if $F(v;A,B)=D(w)$ for some label
matrices. The third leg is fixed during such an operation.

\begin{lemma}\label{lem:moves}
Operations compose and may run in parallel on disjoint labels.
Applying the same linear map to all vectors preserves an operation.
Labels may be permuted and individual vectors may be rescaled.
\end{lemma}
\begin{proof}
For successive pairs $(A,B)$ and $(C,D)$, we have
\[
 F(v;CA,DB)_{ab}=\sum_{y,z} C_{ay}D_{bz}F(v;A,B)_{yz}.
\]
Only $y=z$ contributes, giving the second operation on the first
output. Block diagonal label maps execute a disjoint union of
operations, and linearity permits a common vector map. To permute and
rescale, take the same permutation matrix on both sides and scale
the appropriate rows on one side.
\end{proof}

Consequently we can specify a list by its multiplicity at each word.
Indeed, match the labels in each fiber of two lists with the same
multiplicities, then combine these bijections. A parallel operation
adds the multiplicities of its parts. Unused input labels may be
discarded, and any multiplicity can be carried forward unchanged.

For the three- and four-digit constructions, fix all but one
position to define a line of words. With the corresponding
vectors fixed, inserting a vector into
the free position is a linear map. It suffices by Lemma~\ref{lem:moves}
to construct operations in the plane. Put $[a,b]=\det(a,b)$.

\begin{lemma}[Homogeneous interpolation]\label{lem:interp}
Two inputs $a,b$ with $[a,b]\ne0$ give any one vector $t$.
Three inputs $a,b,c$ with pairwise nonzero determinants give any
two vectors $u,v$ with $[u,v]\ne0$.
\end{lemma}
\begin{proof}
For two inputs use the coefficients in
\begin{equation}\label{eq:pair}
 t=\frac{[t,b]}{[a,b]}a+\frac{[a,t]}{[a,b]}b
\end{equation}
on one label leg and ones on the other. For three inputs put
$Q_a(t)=[t,b][t,c]/([a,b][a,c])$ and define $Q_b,Q_c$ by
interchanging the distinguished input with the appropriate other
input. For any $t,w$,
\begin{equation}\label{eq:quad}
 \sum_{r\in\{a,b,c\}}Q_r(t)[r,w]r=[t,w]t .
\end{equation}
Both identities follow by clearing the nonzero determinants and
expanding the two coordinates. In the first label matrix take row
$t\in\{u,v\}$ to be $(Q_r(t))_r$. In the second take row
$s\in\{u,v\}$ to be $([r,w]/[s,w])_r$ with $w$ the other output.
By~\eqref{eq:quad} the entry at $(t,s)$ is $[t,w]t/[s,w]$. It equals
$t$ for $t=s$ and vanishes otherwise.
\end{proof}

\subsection*{Interpolation on any finite alphabet}
The two formulas above already give all the small moves used in the
tables. To understand which moves can replace one another in a
schedule, we need their general form. Let the letters of an alphabet
stand for distinct directions, represented by nonzero vectors $d_i$.
For letter sets $I,O$ we use $I\to O$ for the operation using one
copy of each listed letter. The two sets need not be disjoint.

\begin{lemma}[One unit of loss]\label{lem:general}
If $|I|=|O|+1$, then $I\to O$ is exact.
\end{lemma}
\begin{proof}
For $O=\varnothing$ discard the input. Otherwise set
\[
 Q_i^I(v)=\prod_{j\in I\setminus\{i\}}
              \frac{[v,d_j]}{[d_i,d_j]}.
\]
We claim that for any set $J$ of $|I|-2$ letters,
\[
 \sum_{i\in I} Q_i^I(v)\Big(\prod_{j\in J}[d_i,d_j]\Big)d_i
     =\Big(\prod_{j\in J}[v,d_j]\Big)v .
\]
For $J=\varnothing$ this is~\eqref{eq:pair}. Otherwise remove
$z\in J$ and choose distinct $a,b\in I$. Expand the factor $[v,d_z]$
as a linear combination of $[v,d_a]$ and $[v,d_b]$ by~\eqref{eq:pair},
and use the same coefficients at every $d_i$. For the component
$[v,d_a]$, the term at $i=a$ vanishes and
\[
 Q_i^I(v)[d_i,d_a]=[v,d_a]Q_i^{I\setminus\{a\}}(v)
 \qquad(i\ne a).
\]
Apply induction with $a$ removed from $I$ and $z$ from $J$. The
component for $b$ works the same way. This proves the claim.

Take the two matrices with entries $A_{ai}=Q_i^I(d_a)$ and
$B_{bi}=Q_b^O(d_i)$ for $a,b\in O$. Apply the claim with
$J=O\setminus\{b\}$, $v=d_a$, dividing by $\prod_{j\in J}[d_b,d_j]$.
The resulting entry is $Q_b^O(d_a)d_a$, precisely the desired diagonal.
\end{proof}

Even with arbitrary label matrices on a line, a large change at
one letter requires a large loss in the total number of labels.

\begin{lemma}\label{lem:loss}
Consider an exact operation on a finite alphabet of distinct
directions in the plane. Let $s_a,t_a$ be the input and output
multiplicities of letter $a$, with totals $M=\sum_a s_a$ and
$N=\sum_a t_a$. Then $M\ge N$ and
\[
 |s_a-t_a|\le M-N \qquad\text{for each }a.
\]
\end{lemma}
\begin{proof}
Write the label matrices as $A,B$ of size $N\times M$.
To see that $A$ has full row rank, use the linear map
$(v_1,v_2)\mapsto\begin{pmatrix}v_1&v_2\end{pmatrix}$ in
Lemma~\ref{lem:test}. Each nonzero output contributes a block
of rank one, so the block diagonal matrix has rank $N$. The
left factor $I_1\otimes A=A$ must therefore have rank $N$.
Using column vectors instead gives the right factor
$I_1\otimes B^{\mathsf T}=B^{\mathsf T}$ of rank $N$.
This argument works over finite fields as well.

Contract with $[d_a,-]$. The contracted input has rank $M-s_a$,
the output rank $N-t_a$. Multiplying by $A$ and $B^{\mathsf T}$
cannot increase rank. By Sylvester's rank inequality each step
loses at most $M-N$, giving the equivalent inequalities
\[
 M-s_a-2(M-N)\le N-t_a\le M-s_a. \qedhere
\]
\end{proof}

The converse shows how to realize every feasible change of
multiplicities on a line.

\begin{lemma}[Splitting a line]\label{lem:split}
The inequalities of Lemma~\ref{lem:loss} suffice for an exact
transformation. The multiplicities can be realized in parallel
by unchanged letters and $M-N$ moves on disjoint occurrences.
Each move has unit loss with disjoint input and output sets.
For six letters this means a discard, a $2\to1$ or a $3\to2$ move.
\end{lemma}
\begin{proof}
Write $L=M-N$, $\delta_a=s_a-t_a$. For $L=0$ the lists match.
If $L>0$, start with $r=0$. Visit the letters in order.
At letter $a$, choose $\epsilon_a$ and replace $r$ by $r'$ via
\[
 r+\delta_a=\epsilon_a L+r',\qquad 0\le r'<L .
\]
Since $|\delta_a|\le L$, the quotient is $-1,0$ or $1$.
A positive quotient requires $s_a>t_a$ and a negative one
requires $t_a>s_a$. Summing the equations gives
$L=L\sum_a\epsilon_a+r_{\rm final}$, so $\sum_a\epsilon_a=1$.

Consume one occurrence at each $+1$ and produce one at each $-1$.
There is one more input than output, so Lemma~\ref{lem:general}
applies. With six letters at most three of these can be inputs. Each changed
letter attains equality in Lemma~\ref{lem:loss} for this move.
For the remaining lists $|\delta_a-\epsilon_a|\le L-1$.
Indeed a nonzero quotient reduces the absolute difference by one,
and for a zero quotient $\delta_a=r'-r$. The remaining loss is $L-1$,
so induction completes the parallel decomposition.
\end{proof}

\section{Turning a balance into a schedule}\label{sec:schedule}
The outputs of one line may serve as inputs on another. If we know
the total demand at each site, can we forget the order of operations?
In general an inventory calculation may spend an output before it is
available. Here the freedom to shorten a move removes that difficulty.

Let $\mathcal V$ be a finite set of sites. A site records only a count.
Each line has its own nonempty finite alphabet and assigns its letters
to sites. The line supplies a vector in $\K^2$ for each letter,
representing distinct directions on that line. Its operations use
the two label maps of Section~\ref{sec:moves} on those vectors.
If several letters on one line share a site, sum their input counts
and, separately, their output counts there. We allow any finite
family of lines. In a grid, the sites are words and a line assigns
a letter to the word obtained by inserting it in the free position.

A stage executes any finite number of such operations on disjoint
input occurrences. Outputs are available at the next stage.
Occurrences may pass through unchanged, and any sublist can be
discarded for free, including at depth zero. Write $s\to_h t$ for a
schedule of at most $h$ stages between nonnegative integral
multiplicity vectors. Put $|s|=\sum_{x\in\mathcal V}s_x$. We write $s\to_* t$
if $s\to_h t$ for some finite $h$.

\begin{theorem}[Integral scheduling]\label{thm:balance}
For prescribed $s,t$, we have $s\to_* t$ if and only if some finite
multiset of moves of Lemma~\ref{lem:general}, with respective input
and output vectors $u_j,v_j$ on $\mathcal V$, satisfies
\begin{equation}\label{eq:balance}
 t+\sum_j u_j\ \le\ s+\sum_j v_j .
\end{equation}
All comparisons are componentwise. A balance with $N$ moves yields
a schedule of at most $N\le |s|-|t|$ stages with the same $s,t$.
The individual moves may change.
\end{theorem}
\begin{proof}
For necessity use Lemma~\ref{lem:split} on each line.
Pass-throughs cancel, discards allow slack, and summing the stage
balances cancels the intermediate inventories. Conversely, summing
\eqref{eq:balance} over sites gives $|t|+N\le |s|$, since each move
loses one occurrence.

If no moves remain, discard the excess. If $u_j\le s$, execute move
$j$, pass the unused inputs through, and replace $s$ by $s-u_j+v_j$.
Deleting $j$ leaves a valid balance. It remains to treat a nonempty
list in which every move is blocked.

For each $j$ choose a site $x_j$ with $s_{x_j}<(u_j)_{x_j}$.
By~\eqref{eq:balance} some move $f(j)$ produces $x_j$. Draw the
dependency from $j$ to $f(j)$ as in Figure~\ref{fig:cycle}. There is
a nonempty set of moves on which $f$ is a permutation. Indeed,
choose a smallest nonempty set closed under $f$. Its image is a
nonempty closed subset, so equals that set.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
  box/.style={draw,rounded corners=1pt,inner sep=5pt,align=center}]
  \node[box] (j) at (0,0) {move $j$};
  \node[box] (k) at (4.1,0) {move $k$};
  \node[box] (l) at (2.05,-1.6) {move $\ell$};
  \draw[->] (j) -- node[above] {$x_j$} (k);
  \draw[->] (k) -- node[below right] {$x_k$} (l);
  \draw[->] (l) -- node[below left] {$x_\ell$} (j);
  \node[anchor=west,align=left] at (5.6,-.7)
   {at move $j$\\[3pt]
    $I_j\to O_j$\\[3pt]
    $\Downarrow$\\[3pt]
    $I_j\setminus\{a\}\to O_j\setminus\{b\}$};
\end{tikzpicture}
\caption{A dependency cycle. An arrow points from the consumer of
the indicated site to a chosen producer. At $j$, delete the input
letter $a$ at $x_j$ and the output letter $b$ at $x_\ell$.
The down arrow changes the prescription before execution.}
\label{fig:cycle}
\end{figure}

For each arrow $j\to f(j)$ in this set, remove one input at $x_j$
from $j$ and one output at $x_j$ from $f(j)$. If several letters
on the relevant side map to that site, choose any one of them.
Each move in the set loses one input and one output, so the sets
of letters still differ in size by one. Lemma~\ref{lem:general}
supplies new matrices even for empty output.
Both sides of~\eqref{eq:balance} decrease by the same vector.
The number of moves stays fixed while their total input count
falls. Induct on the sum of these two counts.
Only executing a move costs a stage.
\end{proof}

The argument works for any collection of allowed moves closed
under deleting one arbitrary input and one arbitrary output when
both are present. In that generality a balance with $N$ moves still
takes at most $N$ stages. The further bound by $|s|-|t|$ uses unit loss.

In Petri net terminology, $s\to_*t$ is equivalent to
\emph{coverability} of marking $t$ from $s$
\cite[Section~IV.E]{Murata}.\label{par:cover}
Use sites as places and all unit-loss moves as transitions.
Firing $u\to v$ replaces $u+r$ by $v+r$. We ask whether such
firings reach some marking at least $t$. Indeed, the construction
above makes one firing at a time until the final discard.
Conversely, summing the changes of any covering sequence
gives~\eqref{eq:balance}.

\subsection*{One integer per line}
To search for a schedule we need not choose a multiset of moves.
Let $A_i$ be the alphabet of line $i$, $m_i=|A_i|$, and let $x(i,a)$
be the site of letter $a\in A_i$. Call $(i,a)$ an incidence. In a sum
over incidences at a site, count letters separately even when they
belong to the same line.

\begin{theorem}[Flow test]\label{thm:flow}
Suppose every site has an incidence. Then $s\to_* t$ if and only if
there are nonnegative integers $L_i$ and real numbers $f_{ia}$ with
\[
 \begin{aligned}
 0\le f_{ia}\le 2L_i,\qquad &\sum_{a\in A_i} f_{ia}=(m_i+1)L_i,\\
 &\sum_{x(i,a)=x} f_{ia}
      =s_x-t_x+\sum_{x(i,a)=x} L_i \quad(x\in\mathcal V).
 \end{aligned}
\]
We have $\sum_i L_i=|s|-|t|$. At fixed feasible losses there is an integral flow.
\end{theorem}

The two sums prescribe the flow out of each line and into each site
in Figure~\ref{fig:flow}. If the prescribed inflow at any site is
negative, the chosen losses are infeasible since every $f_{ia}\ge0$.
Otherwise only a capacitated flow problem remains. Integrality is
classical \cite[pp.~212--213]{FF}. We include a matching proof
to make the treatment of repeated incidences explicit.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
 box/.style={draw,rounded corners=1pt,inner sep=5pt}]
\node[box] (s) at (0,0) {source};
\node[box] (i) at (4,0) {line $i$};
\node[box] (x) at (8,0) {site $x$};
\node[box] (t) at (12,0) {sink};
\draw[->] (s) -- node[above] {$(m_i+1)L_i$} (i);
\draw[->] (i) to[bend left=16] node[above] {$f_{ia}\le 2L_i$} (x);
\draw[->] (i) to[bend right=16] node[below] {$f_{ib}\le 2L_i$} (x);
\draw[->] (x) -- node[above] {$s_x-t_x+\sum L_j$} (t);
\end{tikzpicture}
\caption{Two letters $a,b$ on line $i$ assigned to site $x$.
Middle arrows carry flow separately. The outer arrows must be
saturated. The last sum includes one $L_j$ for every incidence
at $x$, including both incidences shown.}
\label{fig:flow}
\end{figure}

\begin{proof}
Take a balance from Theorem~\ref{thm:balance}. Charge each unit of
slack at a site to any incident line as a one-letter discard.
Let $L_i$ count the moves on line $i$ and let $d_{ia}$ count
consumption minus production of letter $a$ there. Then
$\sum_a d_{ia}=L_i$ and $|d_{ia}|\le L_i$. At each site the signed
counts sum to $s_x-t_x$. Thus $f_{ia}=d_{ia}+L_i$ works. Summing
the two margins of any feasible flow gives the stated total loss.

Conversely, an integral flow specifies inputs $f_{ia}$ and outputs
$L_i$ at every letter of line $i$. Their total difference is $L_i$
and each individual difference lies between $-L_i$ and $L_i$.
Lemma~\ref{lem:split} supplies unit moves and pass-throughs.
Cancelling pass-throughs gives equality in~\eqref{eq:balance} by
the site margins. Theorem~\ref{thm:balance} now applies.

For integrality, give each incidence $2L_i$ units to distribute
between its line and its site. A real flow allocates $f_{ia}$
to the site and the rest to the line. Each site receives its
integer demand and line $i$ receives $(m_i-1)L_i$ units.
Make this many slots at each recipient. Match each unit to a
slot at either of its two recipients. For any subset of units
take the incidences represented in it. The total supply of these
incidences bounds the subset size and fits, by the real allocation,
in the total demand of their neighbors. This is Hall's condition
\cite[Theorem~1]{Hall}. The matching fills all slots since total
supply equals total demand. Counting units matched to site slots
gives the required integral flow.
\end{proof}

\section{Optimal rates from sorted weights}\label{sec:dual}
Fix two inventories $S,T$ on the same finite family, with $T\ne0$.
For $h\ge0$ or $h=*$ consider the rates $p/q$ with $qS\to_h pT$,
where $p\ge0$ and $q\ge1$ are integers. We will certify the largest
rate by assigning a weight to each site. The test on one line
requires only sorting.

\Needspace{17\baselineskip}
\begin{theorem}[Endpoint test]\label{thm:sort}
On a line with $m\ge1$ letters, let $U\ge V\ge0$ be the weights
before and after a stage. Each letter gives an interval $[V_a,U_a]$.
Sort all $2m$ endpoints as $c_1\le\cdots\le c_{2m}$, keeping the
two endpoints of each interval separately even if they coincide.
For a center $\beta\ge0$, let $Z_a=\min\{U_a,\max\{\beta,V_a\}\}$
be the point in that interval closest to $\beta$. The following
are equivalent.
\begin{enumerate}\setlength\itemsep{1pt}
\item Every exact line operation $s\to t$ satisfies $U\cdot s\ge V\cdot t$.
\item The $m+1$ smallest endpoints satisfy
\begin{equation}\label{eq:sort}
 \sum_{j=1}^{m+1}c_j\ \ge\ \sum_a V_a.
\end{equation}
\item The center $\beta=c_{m+1}$ passes the \emph{deviation test}
$\sum_a |Z_a-\beta|\le\beta$.
\end{enumerate}
If the test fails, a single move of unit loss violates the comparison.
\end{theorem}
\begin{proof}
Take $\beta=c_{m+1}$. Mark the first $m+1$ endpoints, breaking ties arbitrarily.
Let $I$ contain letters marked twice and $O$ those never marked.
Counting marks gives $|I|=|O|+1$. Subtract $\sum_a V_a$
from the marked sum. A single mark contributes $V_a$ even in a
tie and so cancels. A double mark leaves the input weight $U_a$,
and an unmarked letter contributes $-V_a$. Thus
\[
 \sum_{j=1}^{m+1}c_j-\sum_a V_a
   =\sum_{a\in I}U_a-\sum_{a\in O}V_a
   = \beta-\sum_a |Z_a-\beta|.
\]
For the last equality subtract $\beta$ from each contributing weight.
A twice-marked letter has $U_a\le \beta$, an unmarked one has
$V_a\ge \beta$, and a single mark puts $\beta$ in the interval.
The first difference is the weight decrease of $I\to O$, which
is exact by Lemma~\ref{lem:general}. This proves necessity.

For sufficiency any center $\beta$ passing the deviation test works.
For an arbitrary line operation put $L=|s|-|t|$. By
Lemma~\ref{lem:loss},
\[
 U\cdot s-V\cdot t\ \ge\ Z\cdot(s-t)
     \ \ge\ L\Big(\beta-\sum_a|Z_a-\beta|\Big)\ \ge\ 0.\qedhere
\]
\end{proof}

Call $U,V$ on the whole set of sites \emph{admissible} if
$U\ge V\ge0$ and~\eqref{eq:sort} holds on every line after
pulling the weights back to its letters. Use real weights.
\Needspace{16\baselineskip}
\begin{theorem}[Rate duality and finite attainment]\label{thm:dual}
For each finite $h\ge0$ the largest rate is
\[
 R_h=\min\frac{W_0\cdot S}{W_h\cdot T}
\]
over nonnegative weights $W_0,\ldots,W_h$ with $W_h\cdot T>0$
and each consecutive pair admissible. With no depth bound the
largest rate is
\[
 R_*=\min\frac{W\cdot S}{W\cdot T}
\]
over admissible stationary pairs $W,W$ with $W\cdot T>0$.
Both minima have integer witnesses. Both rates are rational
and attained with finite multiplicities. In particular, some
$p,q$ attaining $R_*$ admit a schedule of depth at most
$q|S|-p|T|$, without any initial inventory besides $qS$.
\end{theorem}

For a stage, Theorem~\ref{thm:sort} applies independently on each
line. Disjoint inputs let us add the inequalities, while $U\ge V\ge0$
accounts for unused or discarded labels. Iterating gives
$pW_h\cdot T\le qW_0\cdot S$, including at depth zero. Taking the
same weight at every stage proves the stationary upper bound.

\subsection*{Why integral witnesses exist}
We give the elimination argument behind the reverse inequalities.
It is Fourier--Motzkin elimination \cite[Section~12.2]{Schrijver}
with the common denominator retained as an input multiplicity.

\begin{lemma}\label{lem:eliminate}
On a finite set of sites take finitely many pairs $u\to v$ of
nonnegative integral vectors with $|u|\ge |v|$. For any $S,T$
as above there exist nonnegative integer weights $w$ satisfying
$w\cdot u\ge w\cdot v$ for every pair, integers $q>0,p\ge0$,
and a multiset of the pairs such that
\[
 w\cdot T>0,\qquad p(w\cdot T)=q(w\cdot S),\qquad
 pT+\sum_j u_j\le qS+\sum_j v_j .
\]
\end{lemma}
\begin{proof}
We build one finite set of valid weights for all inventories $s,t$.
If $w\cdot t\le w\cdot s$ for every listed weight, then for some
integer $k>0$ the inventories $ks,kt$ have a balance of
the form~\eqref{eq:balance} with these pairs. For no pairs take
the coordinate weights and $k=1$.

On adjoining $u\to v$, write $g_w=w\cdot(v-u)$ for each old
weight and keep those with $g_w\le0$. Also include
$(-g_y)x+g_x y$ whenever $g_x>0>g_y$. These combinations are
nonnegative integer weights, valid for all old pairs, with gain zero
on the new pair. Put $d_w=w\cdot(t-s)$. If all the new comparisons
hold, we can choose a nonnegative rational $r$ with
$d_w\le r g_w$ for every old weight. Indeed, take the maximum of
zero and $d_x/g_x$ for $d_x>0$. Such an $x$ has $g_x>0$.
Each negative gain gives an upper bound $d_y/g_y\ge0$ which
dominates every candidate by the combined comparison.

Write $r=P/Q$ with $Q>0$. The old tests now hold for
$Qs+Pv,Qt+Pu$. By induction take a common multiple $k$ in their
balance. Including $kP$ copies of the new move gives the desired
balance for $kQs,kQt$.

Finally add the all-ones weight, valid by the size condition.
Among the listed weights with $w\cdot T>0$ choose one minimizing
$(w\cdot S)/(w\cdot T)$. Every comparison holds for
$s=(w\cdot T)S$ and $t=(w\cdot S)T$, including those with zero
target weight. The resulting common multiple gives $q,p$.
\end{proof}

\begin{proof}[Attainment in Theorem~\ref{thm:dual}]
For the stationary problem use all moves $I\to O$ of unit loss
on all lines. Each respects the weight given by
Lemma~\ref{lem:eliminate}, so the marked-endpoint construction
in Theorem~\ref{thm:sort} proves admissibility. Theorem~\ref{thm:balance}
turns the integer balance into a finite schedule at the same
multiplicities. Its rate meets the stationary bound.

For finite $h$ use sites $(j,x)$ at times $0,\ldots,h$.
Place the supply $S$ at time zero and the demand $T$ at time $h$.
For each step from $j-1$ to $j$ include every unit-loss move
with inputs at the earlier time and outputs at the later time.
Also include a pass-through for each site between these times.
Apply Lemma~\ref{lem:eliminate}. The weights at successive times
decrease by the pass-through comparisons, so the unit-loss tests
again imply admissibility. Each balance inequality at an intermediate
site says that the next inputs there are covered by the preceding
outputs. Thus the chosen moves can run in parallel at each step.
Discard all excess. At $h=0$ the balance simply says $pT\le qS$.
In all cases the rate meets the corresponding weight bound.
\end{proof}

\subsection*{How many outputs for a given input?}
Fix a depth bound $h$ or allow all finite depths. Write $M(q)$
for the largest integer $p$ with $qS\to_h pT$ or, respectively,
$qS\to_* pT$. We keep $T\ne0$. The following consequence of
attainment parallels the periodicity of one-dimensional knapsack
functions \cite[Theorem~6]{GG}.

\begin{corollary}\label{cor:translation}
Suppose $q_0>0$, $q_0S\to_h p_0T$ and $p_0/q_0=R_h$, allowing
$h=*$ as well. Then $M(q+q_0)\ge M(q)+p_0$ for all $q\ge0$,
with equality for all sufficiently large $q$.
\end{corollary}
\begin{proof}
Zero output is feasible and $q_0p\le p_0q$ bounds every feasible $p$.
This also holds at $q=0$ by the weight bound in Theorem~\ref{thm:dual}.
Run a maximizing schedule alongside the attaining schedule, padding
the shorter one by identities. This proves the inequality.
On each residue class modulo $q_0$ the nonnegative integers
$p_0q-q_0M(q)$ therefore decrease weakly. Once the least value in that
class has been reached they stay constant. There are only $q_0$
classes, so beyond a common threshold we have equality.
\end{proof}

\section{Two images on six directions}\label{sec:frames}
Take inequivalent four-point configurations $X,Y$ as in
Theorem~\ref{thm:main}. We will align three source points with three
target points in two ways. This is the alignment
used at all four lengths. Define
\[
 C_X(r)=\left(\frac{[r,x_1]}{[x_0,x_1]},\frac{[x_0,r]}{[x_0,x_1]}\right).
\]
This linear map sends $x_0,x_1$ to the coordinate vectors and is
invertible by~\eqref{eq:pair}. Both coordinates of $C_X(x_2)$ and
$C_X(x_3)$ are nonzero by distinctness. With coordinatewise
division, define for $\ell=2,3$
\begin{equation}\label{eq:align}
 g_\ell=C_Y^{-1}\diag\left(\frac{C_Y(y_\ell)}{C_X(x_2)}\right)C_X .
\end{equation}
Here $\ell$ indexes the choice of image, independently of the
numbering of terms in~\eqref{eq:action}.

\begin{lemma}\label{lem:six}
The two maps in~\eqref{eq:align} are invertible. The six vectors
\[
 (d_0,d_1,d_2,d_3,d_4,d_5)=
 (y_0,y_1,y_2,y_3,g_2x_3,g_3x_3)
\]
represent six distinct points. Up to individual scalings, the images
of $X$ have letter lists $P=(0,1,2,4)$ and $Q=(0,1,3,5)$.
The target has list $T=(0,1,2,3)$.
\end{lemma}
\begin{proof}
All diagonal factors are invertible. The first two letters go to
the directions of $y_0,y_1$, and $g_\ell x_2=y_\ell$. Thus
Lemma~\ref{lem:outside} forces $g_\ell x_3$ outside the target. To
separate the two outside points, observe that both are obtained
from the corresponding $y_\ell$ by one and the same invertible map
\[
 C_Y^{-1}\diag\left(\frac{C_X(x_3)}{C_X(x_2)}\right)C_Y .
\]
This follows by multiplying coordinates in~\eqref{eq:align}.
The two images must be distinct since $y_2,y_3$ represent distinct directions.
\end{proof}

In particular no extra field-size assumption is needed to choose
these six directions. All determinants used as denominators involve
pairs of distinct directions.

\subsection*{Where the two terms reappear}
For a product word the scaling needed after~\eqref{eq:align} is the
product of its letter scalings. Absorb it on one label leg.
Start with $q$ copies of the multiset union $P^n+Q^n$, retaining
separate labels at coincident words. From now on $P^n,Q^n,T^n$
stand for lists of product vectors in these six directions.
The label operations can mix the two input lists freely. Suppose
their composite has matrices $A=[A_1\mid A_2]$ and
$B=[B_1\mid B_2]$, split by the original list. Since an input
column labelled $(i,h,a)$ is paired only with itself,
\[
 F\big(q(P^n+Q^n);A,B\big)=
 F(qP^n;A_1,B_1)+F(qQ^n;A_2,B_2).
\]
No cross term can occur. If the output is $pT^n$, this gives the
ordinary form of~\eqref{eq:action}, with $g_2$ throughout the
first term and $g_3$ throughout the second. The two incoming
arrows of Figure~\ref{fig:four} mark the column groups used in
this split.

\begin{proof}[Lengths one and two in Theorem~\ref{thm:main}]\label{pr:short}
For one digit select $T$ directly from $P+Q$. For two digits,
keep one copy of each target word already present. To supply the
missing $32$ and $23$, run two stages using~\eqref{eq:pair},
\[
 \begin{array}{ccc}
 04,14\to34 &\qquad& 40,41\to43 \\
 34,35\to32 && 43,53\to23 .
 \end{array}
\]
In each pair the unchanged digit is fixed. The second stage uses
the two new words together with $35,53$ from $Q^2$.
Discard unused labels and split the columns as above.
\end{proof}

\section{Four digits with a shared label}\label{sec:four}
Use the six directions of Lemma~\ref{lem:six} in each coordinate
of a four-digit grid, including at all intermediate stages. The sites
of Section~\ref{sec:schedule} are words in $0,\ldots,5$.
A line fixes three letters and uses exact operations on the six
letters of the free coordinate. Lines may meet, but each input
occurrence can be used only once in a stage. Outputs become
available in the next stage.

\Needspace{20\baselineskip}
\begin{theorem}[Rates at every depth]\label{thm:gain}
For any six distinct directions in the plane, write $P=0124$,
$Q=0135$, $T=0123$ for the letter lists of Lemma~\ref{lem:six}.
Let $R_h$ be the largest $p/q$ for
\[
 q(P^4+Q^4)\longrightarrow pT^4,\qquad
 q\ge1,\quad p\ge0,\quad p,q\text{ integers},
\]
in at most $h$ stages. The maxima and one attaining pair for each are
\[
\begin{array}{c@{\qquad}c@{\qquad}r@{\qquad}r}
\toprule
h&R_h&q&p\\
\midrule
0,1&0&1&0\\
2&35/36&3456&3360\\
3&1445/1443&831168&832320\\
4&2091/2077&1196352&1204416\\
\ge5&721/715&34320&34608\\
\bottomrule
\end{array}
\]
The minimum depth for $p=q>0$ is three. The best line rate
over all depths, $721/715$, first occurs at depth five.
For the configurations of Theorem~\ref{thm:main}, every positive
rate displayed gives an ordinary two-term transformation at
the stated multiplicities.
\end{theorem}

The pairs certify existence. We make no minimality claim for $q$.
The upper bounds in this table concern coordinate lines.
Theorem~\ref{thm:quant} gives the bound $8p\le9q$ for arbitrary
label matrices and digit maps at four digits. We first treat small numbers of copies, then
give the schedules and weight bounds for optimal rates.

\subsection*{Checking a schedule}
Our schedules use the moves of Lemma~\ref{lem:interp}, identities
and free discards. Lemma~\ref{lem:split} shows why these suffice
on every six-letter line. For each stage $t$, count
the uses $U_t(w)$ and outputs $V_t(w)$ of every word $w$.
With $N_0=q(P^4+Q^4)$, check
\begin{equation}\label{eq:inventory}
 U_t(w)\le N_{t-1}(w),\qquad
 N_t(w)=N_{t-1}(w)-U_t(w)+V_t(w).
\end{equation}
The check forbids using labels created in the same stage.
Carry $N_{t-1}-U_t$ forward and execute the operations in
parallel by Lemma~\ref{lem:moves}.

\subsection*{Two and three copies}
Repeating a schedule for $q$ copies in parallel handles multiples of $q$.
To reach every $q\ge2$ we solve two small instances.

\begin{proposition}\label{prop:small}
For any six distinct directions, $q(P^4+Q^4)\to_7 qT^4$ for
every integer $q\ge2$. At $q=3$ five stages suffice.
\end{proposition}
\begin{proof}
There are $864$ lines and $1296$ sites. Theorem~\ref{thm:flow} requires total loss $256q$
and flow $7\cdot256q$. Table~\ref{tab:loss} gives total losses
over all stages. The depth bounds use separate lists of moves
by stage, available with the flows in the accompanying files
(page~\pageref{sec:verify}). Here are the counts for each schedule.
An active line has positive loss.
\[
\begin{array}{c@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{\qquad}l}
 q &\text{active lines}&\text{loss}&\text{flow}&\text{stages}
 &\text{unit moves in successive stages}\\
\midrule
 2&432&512&3584&7&239,\ 112,\ 79,\ 46,\ 20,\ 14,\ 2\\
 3&532&768&5376&5&395,\ 189,\ 137,\ 33,\ 14
\end{array}
\]

\begin{table}[htbp]
\centering\footnotesize\ttfamily
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rrll@{}}
\toprule
$q$&$a$&$*abc$&$abc*$\\
\midrule
2 & 0 & 111111002200112010110201111010110101 & 111100112222111010110101011010010101 \\
2 & 1 & 131111111111111101111110110101111010 & 111111111100211010210101201010200101 \\
2 & 2 & 111101112010222000001100001100000000 & 121010111010112020000000112020000000 \\
2 & 3 & 111110110201001100220200000000001100 & 120101110101000000110202000000110202 \\
2 & 4 & 110101111010001100000000000002000000 & 021010101010112020000000112040000000 \\
2 & 5 & 111010110101000000001100000000000020 & 020101100101000000110202000000110204 \\
\midrule
3 & 0 & 112211112211113210112301220110221001 & 332211332211221021220112111010110101 \\
3 & 1 & 112211112211113210112301220110221001 & 332211332211221021220112111010110101 \\
3 & 2 & 221001221001333020001101001110110000 & 221010221010113100001110220010110100 \\
3 & 3 & 220110220110001110330302110000001101 & 220101220101001101111300111000220001 \\
3 & 4 & 003011003011112010000000111010000110 & 112110112110110110000000111000000000 \\
3 & 5 & 000311000311000000110201001001110101 & 111201111201000000111001000000110100 \\
\bottomrule
\end{tabular}
\caption{Line losses for two and three copies. Read each string
in lexicographic order of $(b,c)$ from $00$ to $55$. Rotate the first
three positions of $*abc$ cyclically. Its digit gives the loss
on each of $*abc$, $ab*c$ and $b*ac$. A digit for $abc*$
applies only to that line. For example, take $q=2$ and $a=1$.
The second digit of each string corresponds to $(b,c)=(0,1)$.
On the left, $3$ is the loss on each of $*101$, $10*1$ and $0*11$.
On the right, $1$ is the loss on $101*$.}
\label{tab:loss}
\end{table}

For each move in the lists, check that the input and output letters
are distinct on each side and that the loss is one. Summing the
repetition counts on each line gives Table~\ref{tab:loss}.
At every stage~\eqref{eq:inventory} holds on all words.
The final inventory is exactly $qT^4$. The same lists determine
the flow by adding the loss on each line to the signed consumption
at each of its letters, as in Theorem~\ref{thm:flow}.

To recover these schedules from the recorded flows, apply the
remainder procedure of Lemma~\ref{lem:split} to $f_{ia}-L_i$,
reading letters in increasing order. Sort the four-character line
patterns lexicographically with $*<0<1<2<3<4<5$, retaining the
extraction order within a line. At each stage scan pending moves
in this order, reserving the inputs of every available move
immediately. Release outputs at the end of the stage. These two
schedules need no cycle shortening.

Finally, subtract two repeatedly until two or three copies remain.
Run the corresponding schedules on disjoint labels in parallel,
padding shorter schedules by identities. This takes at most seven
stages.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, part 1]
Use the directions of Lemma~\ref{lem:six} and the schedule of
Proposition~\ref{prop:small}. Since the two alignments are the
same in every block of copies, the column split of
Section~\ref{sec:frames} still gives just two terms.

For any $d\ge1$, identify the ordinary copy index with the shared
label as in Section~\ref{sec:model}. The slice of $R^{\mathrm{sh}}_d$
at a scalar $\omega$ is $\omega I_d$. With $H_i=\mathrm{id}$,
equation~\eqref{eq:slice} for one copy is the ordinary $d$-copy
error contracted with $z$ and multiplied by $\omega$. Thus the
ordinary equality implies return. Conversely, take $\omega=1$ and
let $z$ run through the coordinate covectors to recover the ordinary
equality entry by entry, with the same label matrices.
\end{proof}

\subsection*{Four stages at eight copies}
It is possible to shorten the schedule by increasing the number
of shared labels. Figure~\ref{fig:four} traces a four-stage
construction with $q=8$. The same notation for specifying many
moves at once will also give our best rates.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,box/.style={draw,align=center,inner sep=5pt}]
 \node[box] (P) at (0,.6) {$8P^4$};
 \node[box] (Q) at (0,-.6) {$8Q^4$};
 \node[box] (a) at (3,0) {$N_0$\\4096};
 \node[box] (b) at (5.6,0) {$N_1$\\3408};
 \node[box] (c) at (8.2,0) {$N_2$\\3040};
 \node[box] (d) at (10.8,0) {$N_3$\\2544};
 \node[box] (e) at (13.4,0) {$8T^4$\\2048};
 \draw[->] (P.east) -- node[above=1pt] {$A_1,B_1$} ([yshift=4pt]a.west);
 \draw[->] (Q.east) -- node[below=1pt] {$A_2,B_2$} ([yshift=-4pt]a.west);
 \foreach \u/\v/\t in {a/b/1,b/c/2,c/d/3,d/e/4}
   \draw[->] (\u) -- node[above] {$t=\t$} (\v);
\end{tikzpicture}
\caption{Eight labels per word in each input list and in the output
list. The incoming arrows pool the labels in $N_0$. Their annotations
$A_i,B_i$ identify the corresponding columns of the final matrices
in Section~\ref{sec:frames}. Each horizontal arrow runs one stage of
Table~\ref{tab:eight} across all positions. Numbers count labels.}
\label{fig:four}
\end{figure}

\Needspace{12\baselineskip}
Read Tables~\ref{tab:eight}, \ref{tab:gain} and~\ref{tab:short}
down each panel, continuing at the top of the next. Pool all rows
with the same stage number within a schedule. For a row
$(t,w,I,O,r)$ let $w[x]$ replace the star by $x$. Form the pair
of sets
\[
 (L,J)=\big(\{w[x]:x\in I\},\{w[y]:y\in O\}\big).
\]
For example $(1,000*,045,23,2)$ uses $0000,0004,0005$ to produce
$0002,0003$, twice. Take all images $(\sigma L,\sigma J)$ under these rules.
\begin{itemize}\setlength\itemsep{1pt}\setlength\parskip{0pt}
\item In Table~\ref{tab:eight}, cyclically shift the positions
and swap $0,1$ in any even number of positions.
\item In Tables~\ref{tab:gain} and~\ref{tab:short}, permute positions
arbitrarily and swap $0,1$ in any subset of positions.
\end{itemize}
In each case one may also exchange $2,3$ and $4,5$ simultaneously
in all positions. Apply the same $\sigma$ to every filled word on both
sides, including its letter at the moving position. Keep each
distinct pair once within this row, then use it $r$ times.
These permutations act on the instructions and need no projective
symmetry.

For instance, in the first row of Table~\ref{tab:eight}, swap
$0,1$ in the first position and at the star. The pattern becomes
\texttt{100*} and the move becomes $145\to23$. If a fixed letter
lies outside $\{0,1\}$, a swap there can adjust the parity without
changing that letter.

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rcccr@{\qquad}rcccr@{\qquad}rcccr@{}}
\toprule
$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$\\
\midrule
1&\texttt{000*}&045&23&2&2&\texttt{02*5}&345&02&1&3&\texttt{22*4}&45&3&1\\
1&\texttt{004*}&04&3&2&2&\texttt{043*}&245&03&1&3&\texttt{225*}&45&3&1\\
1&\texttt{004*}&24&3&1&2&\texttt{0*45}&245&01&2&3&\texttt{23*5}&35&2&1\\
1&\texttt{02*2}&014&35&3&2&\texttt{22*4}&014&35&1&3&\texttt{235*}&35&2&1\\
1&\texttt{022*}&24&3&4&2&\texttt{242*}&024&35&1&3&\texttt{242*}&45&3&1\\
1&\texttt{0*24}&024&35&1&2&\texttt{24*4}&24&3&2&3&\texttt{243*}&014&23&1\\
1&\texttt{02*4}&014&23&1&2&\texttt{244*}&24&0&1&3&\texttt{252*}&45&3&1\\
1&\texttt{024*}&014&23&1&2&\texttt{244*}&24&3&1&3&\texttt{253*}&35&2&1\\
1&\texttt{024*}&014&35&4&2&\texttt{2*55}&015&23&1&4&\texttt{00*2}&045&23&2\\
1&\texttt{0*42}&24&3&1&2&\texttt{25*5}&35&2&1&4&\texttt{020*}&045&23&2\\
1&\texttt{04*2}&24&3&2&3&\texttt{004*}&045&23&1&4&\texttt{0*22}&014&23&2\\
1&\texttt{0*44}&24&3&2&3&\texttt{020*}&45&3&1&4&\texttt{02*2}&45&3&2\\
1&\texttt{04*4}&24&3&2&3&\texttt{0*22}&045&23&1&4&\texttt{022*}&045&23&1\\
1&\texttt{04*4}&24&5&2&3&\texttt{02*2}&045&23&1&4&\texttt{022*}&24&3&1\\
1&\texttt{044*}&024&35&1&3&\texttt{0*24}&014&23&1&4&\texttt{02*3}&045&23&1\\
1&\texttt{22*4}&014&35&1&3&\texttt{024*}&014&23&1&4&\texttt{02*3}&45&3&2\\
1&\texttt{224*}&04&3&1&3&\texttt{040*}&04&3&1&4&\texttt{023*}&45&3&1\\
1&\texttt{24*4}&014&23&1&3&\texttt{040*}&24&3&2&4&\texttt{22*3}&045&23&1\\
1&\texttt{444*}&24&3&2&3&\texttt{0*42}&014&23&1&4&\texttt{223*}&045&23&1\\
2&\texttt{000*}&145&23&2&3&\texttt{0*42}&24&3&2&4&\texttt{232*}&245&03&1\\
2&\texttt{00*2}&045&23&1&3&\texttt{0*43}&24&3&1&&&&&\\
2&\texttt{00*2}&245&03&1&3&\texttt{222*}&04&3&3&&&&&\\
\bottomrule
\end{tabular}
\caption{Four stages for $8(P^4+Q^4)\longrightarrow 8T^4$. Read each panel downwards. Multiplicity $r$ applies after removing duplicates within the row.}
\label{tab:eight}
\end{table}

\Needspace{18\baselineskip}
\begin{proof}[Checking the four-stage construction]
For Table~\ref{tab:eight}, computation by~\eqref{eq:inventory}
gives the lists of sizes in Figure~\ref{fig:four} and final
multiplicity $8$ at each word of $T^4$, zero elsewhere.
\par\smallskip
\noindent\begin{minipage}{\linewidth}
These loops verify Tables~\ref{tab:eight} and~\ref{tab:gain} using integer counts.
\begin{quote}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
Initialize $N$ with $q$ copies of each word of each input list.\\
For each stage in order, set $U=V=0$.\\
\>For each row of that stage, start with an empty set $C$.\\
\>\>Insert in $C$ each pair of sets under the allowed permutations.\\
\>\>For each $(L,J)\in C$, add $r$ to $U$ on $L$ and to $V$ on $J$.\\
\>For every word $w$, check $U(w)\le N(w)$ and set\\
\>\>$N(w)\gets N(w)-U(w)+V(w)$.\\
Check $N(w)=p$ on $T^4$ and $N(w)=0$ elsewhere.
\end{tabbing}
\end{quote}
\end{minipage}\par\noindent
Thus the composite gives two matrices of size $2048\times4096$.
Splitting the columns gives the transformation with $d=8$ in
Theorem~\ref{thm:main}, part 1.
\end{proof}

The weights in Section~\ref{sec:optimal} also guided the search
for Table~\ref{tab:gain}. We retained moves preserving the total
weight and searched for integer multiplicities satisfying
\eqref{eq:inventory} in five stages. Verification uses just the
resulting rows.

\begin{proof}[Five-stage attainment in Theorem~\ref{thm:gain}]
Use the same loops on Table~\ref{tab:gain} with $q=34320$ and
$p=34608$. The initial size and the five successive sizes are
\[
 17571840,\quad16327776,\quad14436480,\quad
 12722016,\quad10745472,\quad8859648.
\]
For Table~\ref{tab:gain}, the availability checks pass at every
stage and the final list is exactly $34608 T^4$.
Since $715\cdot34608=721\cdot34320$, the claimed ratio is achieved.
The column split gives the asserted two terms.
\end{proof}

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rcccr@{\qquad}rcccr@{\qquad}rcccr@{}}
\toprule
$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$\\
\midrule
1&\texttt{004*}&014&23&1326&2&\texttt{244*}&012&35&72&4&\texttt{004*}&014&23&4442\\
1&\texttt{022*}&024&35&1147&2&\texttt{255*}&035&24&874&4&\texttt{025*}&345&02&2423\\
1&\texttt{024*}&024&35&2513&2&\texttt{445*}&02&3&296&4&\texttt{222*}&04&3&4362\\
1&\texttt{044*}&024&35&863&2&\texttt{445*}&024&13&1430&4&\texttt{224*}&024&13&780\\
1&\texttt{224*}&024&35&3474&3&\texttt{004*}&024&13&4442&4&\texttt{234*}&045&23&455\\
1&\texttt{244*}&024&35&4290&3&\texttt{024*}&014&23&2010&4&\texttt{234*}&245&03&845\\
1&\texttt{444*}&24&5&3336&3&\texttt{024*}&045&23&1330&5&\texttt{002*}&045&23&2889\\
1&\texttt{444*}&024&35&2622&3&\texttt{044*}&24&3&2&5&\texttt{002*}&245&03&1755\\
2&\texttt{000*}&045&23&8508&3&\texttt{044*}&245&03&1387&5&\texttt{022*}&245&03&5993\\
2&\texttt{002*}&45&3&1326&3&\texttt{045*}&45&2&1180&5&\texttt{023*}&045&23&2194\\
2&\texttt{022*}&014&23&15854&3&\texttt{225*}&45&3&1748&5&\texttt{222*}&014&23&72\\
2&\texttt{044*}&024&35&3032&3&\texttt{245*}&245&03&1300&5&\texttt{223*}&045&23&4314\\
2&\texttt{234*}&014&23&852&4&\texttt{002*}&045&23&4442&5&\texttt{223*}&245&03&12\\
\bottomrule
\end{tabular}
\caption{Five stages for $34320(P^4+Q^4)\longrightarrow34608T^4$. Here all position permutations and all subsets of positions for the $0,1$ swaps are allowed.}
\label{tab:gain}
\end{table}

\Needspace{17\baselineskip}
\subsection*{Why the same rank tests cannot settle one copy}
For a linear matrix test $\Phi$ of Lemma~\ref{lem:test} write
$L_\Phi(v)=\sum_a\rk \Phi(v_a)$.
\begin{corollary}\label{cor:barrier}
For the two maps in~\eqref{eq:align}, let $v_i$ be the list of
all source words of length four after applying the corresponding
map in every digit. Let $y$ be the target list, with one copy per word
throughout. Every such $\Phi$ satisfies
\[
 721 L_\Phi(y)\le715\big(L_\Phi(v_1)+L_\Phi(v_2)\big).
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:test} to any of these constructions. Each word
contributes its rank once per copy, giving
\[
 pL_\Phi(y)\le q\big(L_\Phi(v_1)+L_\Phi(v_2)\big).
\]
Taking $p=q=8$ and dividing by eight gives the one-copy inequality
in~\eqref{eq:test} with zero error. Taking $p=34608$ and $q=34320$
and dividing by their common factor gives the stronger bound.
\end{proof}
Thus the necessary test inequality for one copy always holds for
this pair. The corollary gives no label matrices for one copy.

\subsection*{How close to the rate bound at fixed input?}
Let $M(q)$ be the largest output multiplicity with $q$ inputs per
word in each list at unrestricted depth on this grid. Thus the input
and target inventories of Section~\ref{sec:dual} are $P^4+Q^4$ and
$T^4$, respectively. By Corollary~\ref{cor:translation} and Theorem~\ref{thm:gain},
$M(q+34320)=M(q)+34608$ for all sufficiently large $q$.
We can already give exact values on a set of residue classes
starting with their smallest members.

\begin{corollary}\label{cor:counts}
Write $q=34320k+r$, $0\le r<34320$, and put $r'=0$ if
$r=1$ and $r'=r$ otherwise. Then
\[
 34608k+r'\le M(q)\le 34608k+r+\lfloor6r/715\rfloor.
\]
The lower count takes at most seven stages. The two bounds differ
by at most $287$ and agree for $r=0$ and $2\le r\le119$.
\end{corollary}
\begin{proof}
Use $k$ copies of Table~\ref{tab:gain} in parallel. For the
remainder apply Proposition~\ref{prop:small} if $r\ge2$ and
discard the remainder otherwise. Section~\ref{sec:frames} gives
the two-term transformation at these counts. The upper bound
follows from $715M(q)\le721q$ by integer division. At $r=1$
the two bounds are $34608k$ and $34608k+1$, giving $0$ and $1$ at $q=1$.
\end{proof}

\section{A stationary weight for the six-letter grid}\label{sec:optimal}
\begin{proof}[Bound at arbitrary depth in Theorem~\ref{thm:gain}]
Give the words nonnegative integer weights $W$.
On each line apply the deviation test of Theorem~\ref{thm:sort}
with the same weights $U_a=V_a=w_a$ before and after a stage.
Thus $Z_a=w_a$, and it suffices to find a center $\beta\ge0$ with
\begin{equation}\label{eq:weight}
 \sum_a |w_a-\beta|\le \beta.
\end{equation}
The center may vary by line. The total weight then cannot
increase under parallel operations or composition.

Table~\ref{tab:weight} specifies the weights. Read $0,1,2,3,4,5$
as $c,c,a,b,u,v$ respectively. Each $c$ denotes either of the
two letters, each with the listed weight. Ignore the order of
positions and allow the simultaneous exchange $a\leftrightarrow b$,
$u\leftrightarrow v$. For example, $buuu$ becomes $avvv$ and
has weight $9$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}cr@{\qquad}cr@{\qquad}cr@{\qquad}cr@{\qquad}cr@{}}
\toprule
type&$W$&type&$W$&type&$W$&type&$W$&type&$W$\\
\midrule
$cccc$&22&$ccab$&50&$ccuv$&20&$caav$&31&$cavv$&15\\
$aaaa$&31&$aabb$&62&$aauv$&20&$auuu$&6&$uuuu$&4\\
$ccca$&31&$ccau$&20&$caaa$&31&$cabu$&26&$cuuu$&9\\
$aaab$&51&$aabu$&26&$aavv$&16&$auuv$&8&$uuuv$&10\\
$cccu$&20&$ccav$&30&$caab$&51&$cauu$&6&$cuuv$&10\\
$aaau$&20&$aabv$&36&$abuu$&10&$auvv$&18&$uuvv$&10\\
$ccaa$&31&$ccuu$&10&$caau$&20&$cauv$&20&&\\
$aaav$&31&$aauu$&6&$abuv$&26&$avvv$&9&&\\
\bottomrule
\end{tabular}
\caption{Weights of individual four-letter words, up to permutation
of the positions and simultaneous exchange of the two pairs.}
\label{tab:weight}
\end{table}

Fix the three other letters in each possible way. Looking up the six
entries and taking the weight at $0$ as center verifies
\eqref{eq:weight} in every case. For instance, with three fixed
letters of type $c$ the weights in letter order are
$(22,22,31,31,20,20)$. At $\beta=22$ the absolute deviations
sum to $0+0+9+9+2+2=22$. Sum over the $256$ ordered words of
each list, counting $0$ and $1$ separately, to obtain
\[
 W(P^4)=5047,\qquad W(Q^4)=5047,\qquad W(T^4)=10010.
\]
Consequently $10010p\le10094q$. Dividing by $14$ gives the
claimed $715p\le721q$.
\end{proof}

\section{What changes with depth?}\label{sec:time}
A stationary weight cannot give a sharper bound for a short
schedule. If it is nonincreasing on every stage, it must also
respect the five-stage transformation of Table~\ref{tab:gain}.
We therefore assign each word a weight that may depend on the
number of stages left.

\begin{proof}[Short depths in Theorem~\ref{thm:gain}]
The output word $2233$ differs in at least two positions from
every input word. Every line through it starts empty, so no first
stage can produce it. Discarding the input gives rate zero even
at depth zero.

Fix $h\in\{2,3,4\}$ and use the columns $W_0,\ldots,W_h$ of
Table~\ref{tab:time} for that horizon. At stage $j$, let
$U=W_{j-1}$ and $V=W_j$. They satisfy $U\ge V\ge0$ word by
word, which takes care of pass-throughs and discards.
For each line separately choose an integer $\beta\ge0$ and put
\begin{equation}\label{eq:bridge}
 Z_a=\min\{U_a,\max\{\beta,V_a\}\}.
\end{equation}
Here $U_a,V_a$ denote the two weights on the word with moving
letter $a$. We choose $\beta$ so that $\sum_a|Z_a-\beta|\le \beta$.
Figure~\ref{fig:bridge} shows how this can work even when
$Z$ differs from both endpoint vectors.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.14cm,y=.62cm,>=Stealth,font=\small]
 \foreach \i/\u/\v/\x in {0/4/4/4,1/4/4/4,2/4/4/4,3/6/5/5,4/1/0/1,5/6/4/4}{
   \node at (\i,4.55) {$\i$};
   \node at (\i,3.4) {$\u$};
   \node[draw,fill=black!8,inner sep=3pt] at (\i,1.7) {$\x$};
   \node at (\i,0) {$\v$};
   \draw[->] (\i,3) -- (\i,2.24);
   \draw[->] (\i,1.16) -- (\i,.36);
 }
 \node[anchor=east] at (-.6,4.55) {letter $a$};
 \node[anchor=east] at (-.6,3.4) {before $U_a$};
 \node[anchor=east] at (-.6,1.7) {line weight $Z_a$};
 \node[anchor=east] at (-.6,0) {after $V_a$};
 \draw (-.38,4) -- (5.38,4);
 \node[anchor=west] at (5.8,1.7) {$\beta=4$};
\end{tikzpicture}
\caption{First stage at depth two, line $\mathtt{*024}$.
Arrows mean weak decrease within a column. Choosing the value
closest to $4$ in each interval $[V_a,U_a]$ gives total deviation
$1+3=4$ from the center.}
\label{fig:bridge}
\end{figure}

By~\eqref{eq:weight} and $V_a\le Z_a\le U_a$, every exact operation
on this line satisfies
\[
 \sum_a V_a t_a\le \sum_a Z_a t_a\le
 \sum_a Z_a s_a\le\sum_a U_a s_a.
\]
Intersecting lines may use different $Z$. Since their inputs
are disjoint, we can sum these inequalities over the whole stage.

For this check we use only the sufficiency argument of
Theorem~\ref{thm:sort}. Any center passing the deviation test
works. For each consecutive pair of columns within one horizon,
try $\beta=0,\ldots,21$ in~\eqref{eq:bridge} at each of the four positions
and each triple of fixed letters. Every line admits such a center.
The endpoint sums, in the order $h=2,3,4$, are
\[
 \big(W_0(P^4)+W_0(Q^4),W_h(T^4)\big)
   =(1820,1872),\ (2890,2886),\ (4182,4154).
\]
Multiplying the first entry by $q$ and the second by $p$ gives
the input and output totals. Their comparison yields the three
upper bounds.

For equality, use Table~\ref{tab:short} with the respective $q,p$
of Theorem~\ref{thm:gain}. Run the loops of Section~\ref{sec:four},
replacing the last line by a check that $N(w)\ge p$ on $T^4$.
Availability holds throughout and every final demand is met.
The sizes before final projection are
\[
\begin{array}{c@{\qquad}rrrrr}
h & |N_0| & |N_1| & |N_2| & |N_3| & |N_4|\\
\midrule
2&1769472&1323232&927264\\
3&425558016&331742400&271834752&213905088\\
4&612532224&539779200&493279776&389966976&308330496
\end{array}
\]
Discarding the surplus removes $67104$, $831168$ and $0$ labels,
respectively. The column split of Section~\ref{sec:frames} gives
the two-term transformations. As $35/36<1<1445/1443$, two stages
cannot give unit rate and three suffice by discarding further
outputs. Finally $2091/2077<721/715$, so five stages are necessary
for the largest rate.
\end{proof}

\section{Three digits without a catalyst}\label{sec:three}
For three digits we can work with a single copy, handling one
position per stage. Figure~\ref{fig:mix} shows the list sizes.
Use the three-letter words $abc$ in the six directions of
Lemma~\ref{lem:six}. Start from the multiset union $N_0=P^3+Q^3$
and end at $N_3=T^3$. Table~\ref{tab:stages} gives $N_1,N_2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, font=\small,
    place/.style={draw, inner sep=6pt, align=center}]
  \node[place] (P) at (0,.63) {$P^3$};
  \node[place] (Q) at (0,-.63) {$Q^3$};
  \node[place] (s) at (2.3,0) {$N_0$\\128};
  \node[place] (t) at (5,0) {$N_1$\\100};
  \node[place] (u) at (7.7,0) {$N_2$\\80};
  \node[place] (v) at (10.4,0) {$T^3$\\64};
  \draw[->] (P.east) -- ([yshift=4pt]s.west);
  \draw[->] (Q.east) -- ([yshift=-4pt]s.west);
  \draw[->] (s) -- node[above] {first} (t);
  \draw[->] (t) -- node[above] {second} (u);
  \draw[->] (u) -- node[above] {third} (v);
\end{tikzpicture}
\caption{The two arrows into $N_0$ retain separate labels even for
coincident words. Each horizontal arrow acts on lines in the indicated
digit using only the label maps. The numbers count labels at the
start and after each stage. Table~\ref{tab:stages} specifies the intermediate lists.}
\label{fig:mix}
\end{figure}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{c@{\quad}rrrrrr@{\qquad}rrrrrr}
\toprule
 &\multicolumn{6}{c}{$N_1$}&\multicolumn{6}{c}{$N_2$}\\
\cmidrule(lr){2-7}\cmidrule(lr){8-13}
$b\backslash c$&0&1&2&3&4&5&0&1&2&3&4&5\\
\midrule
0&2221&2221&1110&1101&0021&1101&2221&2221&0000&0001&0011&1101\\
1&2221&2221&1110&1101&0021&1101&2221&2221&0000&0001&0011&1101\\
2&0021&0021&1101&0000&1110&0000&0022&0022&2200&1100&1110&1101\\
3&0012&0012&0000&1110&0000&1101&1112&1112&1111&2210&0010&0000\\
4&1101&1101&1101&0000&1101&0000&0000&0000&0000&0000&0000&0000\\
5&1101&1101&0000&1101&0000&1101&0000&0000&0000&0000&0000&0000\\
\bottomrule
\end{tabular}
\caption{In cell $(b,c)$ the four decimal digits give the multiplicities
of $abc$ for $a=0,1,2,3$ in order. First letters 4 and 5 have
multiplicity zero in both tables.}
\label{tab:stages}
\end{table}

\Needspace{22\baselineskip}
\begin{proof}[Length three in Theorem~\ref{thm:main}]
For stage $j$ subtract $N_j$ from $N_{j-1}$ along the moving
coordinate. A positive difference consumes a letter, a negative
one produces it. Pass matching copies through unchanged.
For $j=1$ read a single cell $(b,c)$, appending two zeros in
$N_1$. For $j=2$ follow digit $a$ down column $c$.
For $j=3$ follow digit $a$ across row $b$. Here is a check
on the line with both fixed letters zero in each stage, showing
the six multiplicities in order.
\[
\begin{array}{c@{\quad}c@{\,\longrightarrow\,}c@{\qquad}l}
 j&\multicolumn{2}{c}{\text{multiplicities}}&\text{change}\\
 1& (2,2,1,1,1,1)&(2,2,2,1,0,0)&45\to2\\
 2& (2,2,0,0,1,1)&(2,2,0,1,0,0)&45\to3\\
 3& (2,2,0,0,0,1)&(1,1,1,1,0,0)&015\to23
\end{array}
\]
Applying this subtraction to all of Table~\ref{tab:stages} gives
$28,20,16$ changed lines respectively. On each such line the
nonzero differences are $\pm1$ and the numbers of consumed and
produced letters form one of $(1,0),(2,1),(3,2)$. Thus each change
is a discard or an operation of Lemma~\ref{lem:interp}. The three
stages compose to give two $64\times128$ label matrices.
Section~\ref{sec:frames} splits each into two sets of $64$ columns,
one per alignment. Corollary~\ref{cor:one} excludes a single term.
\end{proof}

\Needspace{9\baselineskip}
\subsection*{Open questions at four and five digits}
At four digits, can the shared label
be removed? Theorem~\ref{thm:quant} already forces every digit
map in a one-copy solution to be invertible. For our two alignments,
Corollary~\ref{cor:barrier} rules out an obstruction by
the common rank inequality~\eqref{eq:test}. For line operations,
Theorem~\ref{thm:flow} leaves just one integer per line to
choose. Even a negative answer for these schedules would leave
open the possibility of more general label maps.

The four-digit bound $8p\le9q$ for arbitrary label maps and the
line construction at rate $721/715$ leave the best two-term
rate undetermined. At five digits the largest partial list attainable under invertible digit maps with one
copy is also undetermined here. We have only the upper bound $1008$.

\clearpage
\section*{Verification and AI assistance}\label{sec:verify}
{\raggedright\setlength{\parskip}{3pt}
Use tag \texttt{v1.0.1} of \url{https://github.com/ixixi/atg-papers}.
From the root, run \mbox{\texttt{python3 checks/DE/verify.py}} with
Python 3.10 or later. It checks all seven tables using
\texttt{checks/DE/certificates.json} and the standard library.
The script calls the target alphabet $T$ of Section~\ref{sec:frames}
\texttt{S}. It reconstructs flows, checks inventory before each stage,
and verifies the stationary and timed weight bounds.
For the two small schedules, the \texttt{moves} lists in
\texttt{copies2} and \texttt{copies3} specify stage, line pattern,
input letters, output letters and repetition count, in that order.

For the general proofs, \texttt{FORMALIZATION.md} links statements
to Lean declarations. \texttt{checks/Verify.lean} prints types,
proofs and axiom dependencies. In \texttt{ATG/E/}, start with
\texttt{static\_iff} in \texttt{StaticBalance.lean} for
Theorem~\ref{thm:balance} and \texttt{rate\_dual} and
\texttt{stationary\_dual} in \texttt{RateDual.lean} and
\texttt{Stationary.lean} for Theorem~\ref{thm:dual}.

For Theorem~\ref{thm:main}, \texttt{all\_return} in
\texttt{AllLabels.lean} gives the shared index for every $d\ge2$.
In \texttt{Multiplicity.lean}, \texttt{shared\_iff} proves the
identification in both directions. See \texttt{exact\_split},
\texttt{return\_split} and \texttt{five\_rate} for unequal multiplicities.

For Theorem~\ref{thm:flow} see \texttt{filled\_iff} in
\texttt{IntegralFlow.lean}. The matching proof uses Hall's theorem
in Mathlib. For Table~\ref{tab:loss}, \texttt{Small2.lean} and
\texttt{Small3.lean} check the stage lists and \texttt{SmallFlow.lean}
checks the flows. In these arrays select the position of the star,
then index by the three fixed letters in cyclic order starting just
after the star. Read each flow entry as six decimal digits from right
to left for letters $0$ through $5$, padding with zeros.

The expanded instructions for Tables~\ref{tab:eight}, \ref{tab:gain}
and~\ref{tab:short} are in \texttt{Eight.lean}, \texttt{Gain.lean}
and \texttt{Short2.lean} through \texttt{Short4.lean}, respectively.
The theorem \texttt{sharp\_rates} in \texttt{LineRates.lean}
combines the schedules and weight bounds. See \texttt{FixedInput.lean}
and \texttt{LabelCounts.lean} for the fixed-input recurrence and bounds.
\par}
AI systems contributed candidate results and proofs, manuscript
drafting, Lean formalization, and checks of the arguments and tables.

\clearpage
\appendix
\section{Certificates for short schedules}\label{sec:tables}
The three schedules below use the full position permutations and
independent $0,1$ swaps of Table~\ref{tab:gain}. The integer $r$
is the number of uses of \emph{each distinct image} of that row.
Start a fresh inventory at every new horizon $h$.

\begin{table}[!htbp]
\centering\small\renewcommand{\arraystretch}{.96}\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rcccr@{\qquad}rcccr@{\qquad}rcccr@{}}
\toprule
\multicolumn{15}{c}{$h=2$}\\
$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$\\
\midrule
1&\texttt{000*}&014&23&6&1&\texttt{222*}&014&35&8&2&\texttt{022*}&24&3&251\\
1&\texttt{002*}&024&13&93&1&\texttt{222*}&024&35&432&2&\texttt{022*}&014&23&791\\
1&\texttt{004*}&014&23&566&1&\texttt{224*}&04&3&420&2&\texttt{023*}&45&2&678\\
1&\texttt{004*}&024&13&557&1&\texttt{244*}&24&0&198&2&\texttt{023*}&045&23&186\\
1&\texttt{022*}&04&3&311&1&\texttt{444*}&02&4&1134&2&\texttt{222*}&014&23&840\\
1&\texttt{024*}&24&3&1207&1&\texttt{444*}&014&25&864&2&\texttt{222*}&245&03&436\\
1&\texttt{024*}&014&23&521&2&\texttt{000*}&045&23&876&2&\texttt{223*}&014&23&404\\
1&\texttt{044*}&014&25&48&2&\texttt{002*}&045&23&730&2&\texttt{223*}&024&13&218\\
1&\texttt{222*}&014&23&872&2&\texttt{002*}&245&03&110&2&\texttt{244*}&02&3&246\\
\midrule
\multicolumn{15}{c}{$h=3$}\\
$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$\\
\midrule
1&\texttt{004*}&04&3&138528&2&\texttt{000*}&014&23&58248&2&\texttt{224*}&024&13&17172\\
1&\texttt{022*}&04&3&180108&2&\texttt{000*}&045&23&30942&2&\texttt{234*}&24&3&60462\\
1&\texttt{024*}&24&3&102254&2&\texttt{002*}&045&23&24699&2&\texttt{234*}&014&23&43578\\
1&\texttt{024*}&014&35&152372&2&\texttt{002*}&245&03&73173&2&\texttt{444*}&04&3&51948\\
1&\texttt{044*}&024&13&138528&2&\texttt{004*}&014&23&58440&3&\texttt{000*}&045&23&60066\\
1&\texttt{222*}&014&35&69456&2&\texttt{004*}&024&13&40044&3&\texttt{002*}&045&23&147594\\
1&\texttt{224*}&24&3&190428&2&\texttt{024*}&045&23&6922&3&\texttt{022*}&045&13&120972\\
1&\texttt{224*}&014&23&17076&2&\texttt{025*}&045&23&15795&3&\texttt{022*}&045&23&17556\\
1&\texttt{244*}&04&2&17172&2&\texttt{025*}&345&02&53469&3&\texttt{023*}&045&23&74772\\
1&\texttt{244*}&24&3&208080&2&\texttt{222*}&024&35&17292&3&\texttt{222*}&245&03&17292\\
1&\texttt{444*}&24&0&51948&2&\texttt{222*}&045&23&34728&3&\texttt{223*}&045&23&104040\\
\midrule
\multicolumn{15}{c}{$h=4$}\\
$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$&$t$&$w$&$I$&$O$&$r$\\
\midrule
1&\texttt{004*}&04&3&186822&2&\texttt{044*}&245&03&27828&3&\texttt{222*}&045&23&81798\\
1&\texttt{004*}&024&13&19104&2&\texttt{045*}&45&2&79248&3&\texttt{223*}&045&23&78460\\
1&\texttt{022*}&014&35&39230&2&\texttt{224*}&024&35&68420&3&\texttt{224*}&45&3&96184\\
1&\texttt{024*}&024&35&5020&2&\texttt{234*}&24&3&76104&3&\texttt{225*}&45&3&40656\\
1&\texttt{044*}&024&35&186324&2&\texttt{234*}&014&23&10040&3&\texttt{234*}&45&3&20080\\
1&\texttt{222*}&014&23&2016&2&\texttt{244*}&05&3&1008&3&\texttt{234*}&014&23&24000\\
1&\texttt{222*}&024&35&81798&2&\texttt{244*}&045&13&43072&4&\texttt{002*}&045&23&208501\\
1&\texttt{224*}&024&13&76104&2&\texttt{245*}&04&3&10040&4&\texttt{002*}&245&03&65778\\
1&\texttt{244*}&024&13&42312&2&\texttt{255*}&035&12&20328&4&\texttt{022*}&045&13&185206\\
1&\texttt{244*}&024&35&64160&3&\texttt{000*}&045&23&297072&4&\texttt{022*}&045&23&28946\\
1&\texttt{444*}&24&0&88560&3&\texttt{002*}&045&23&52637&4&\texttt{023*}&045&23&51624\\
1&\texttt{444*}&024&13&60984&3&\texttt{004*}&04&3&13914&4&\texttt{223*}&045&23&69750\\
2&\texttt{022*}&45&3&39230&3&\texttt{022*}&04&3&318512&4&\texttt{223*}&245&03&2342\\
2&\texttt{024*}&014&35&152872&3&\texttt{024*}&045&23&51624&&&&&\\
2&\texttt{024*}&024&35&42640&3&\texttt{025*}&345&02&107076&&&&&\\
\bottomrule
\end{tabular}
\caption{Attaining schedules for depths two through four. Within
each block read downwards, pooling all three panels by stage $t$.}
\label{tab:short}
\end{table}

\clearpage
\noindent
For each horizon the next table gives one weight per word at
each time. The types and conventions are those of
Table~\ref{tab:weight}, in a different order.
The test in Section~\ref{sec:time} uses only integer arithmetic.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{@{}c@{\qquad}rrr@{\qquad}rrrr@{\qquad}rrrrr@{}}
\toprule
 &\multicolumn{3}{c}{$h=2$}&\multicolumn{4}{c}{$h=3$}&\multicolumn{5}{c}{$h=4$}\\
\cmidrule(r){2-4}\cmidrule(r){5-8}\cmidrule{9-13}
type&$W_0$&$W_1$&$W_2$&$W_0$&$W_1$&$W_2$&$W_3$&$W_0$&$W_1$&$W_2$&$W_3$&$W_4$\\
\midrule
$cccc$&4&4&4&6&6&6&6&10&10&10&10&10\\
$ccca$&6&6&6&9&9&9&9&13&13&13&13&13\\
$cccu$&4&4&0&6&6&6&0&8&8&8&8&8\\
$ccaa$&6&6&6&9&9&9&9&13&13&13&13&13\\
$ccab$&10&10&8&14&14&14&14&20&20&20&20&20\\
\addlinespace[2pt]
$ccau$&4&4&4&6&6&6&0&8&8&8&8&0\\
$ccav$&6&4&4&8&8&8&6&12&12&12&12&10\\
$ccuu$&0&0&0&2&2&2&0&4&4&4&2&0\\
$ccuv$&4&4&0&6&6&4&0&8&8&8&8&0\\
$caaa$&6&6&6&9&9&9&9&13&13&13&13&13\\
\addlinespace[2pt]
$caab$&10&10&10&15&15&15&15&21&21&21&21&21\\
$caau$&4&4&4&6&6&6&6&8&8&8&8&0\\
$caav$&10&6&4&9&9&9&6&13&13&13&13&0\\
$cabu$&6&5&0&8&8&8&0&11&11&11&11&0\\
$cauu$&1&0&0&2&2&2&0&3&3&3&0&0\\
\addlinespace[2pt]
$cauv$&6&4&0&6&6&4&0&8&8&8&7&0\\
$cavv$&0&0&0&4&3&2&0&8&6&6&3&0\\
$cuuu$&0&0&0&1&0&0&0&3&3&0&0&0\\
$cuuv$&2&0&0&3&2&2&0&4&4&4&3&0\\
$aaaa$&6&6&6&9&9&9&9&13&13&13&13&13\\
\addlinespace[2pt]
$aaab$&10&10&10&15&15&15&15&21&21&21&21&21\\
$aaau$&4&4&0&6&6&6&6&8&8&8&8&0\\
$aaav$&10&6&0&9&9&9&0&13&13&13&13&0\\
$aabb$&14&14&14&18&18&18&18&28&28&28&28&28\\
$aabu$&6&4&0&8&8&8&0&11&11&11&11&0\\
\addlinespace[2pt]
$aabv$&10&10&0&10&10&10&8&17&17&17&17&0\\
$aauu$&0&0&0&2&2&2&0&3&3&3&0&0\\
$aauv$&10&4&0&6&6&6&0&8&8&8&0&0\\
$aavv$&0&0&0&4&4&2&2&9&9&9&4&0\\
$abuu$&6&0&0&4&2&2&0&6&6&6&0&0\\
\addlinespace[2pt]
$abuv$&4&0&0&8&8&6&4&11&11&11&0&0\\
$auuu$&0&0&0&0&0&0&0&3&3&0&0&0\\
$auuv$&4&0&0&4&2&2&2&4&3&3&3&0\\
$auvv$&0&0&0&4&4&2&2&8&8&4&3&0\\
$avvv$&0&0&0&0&0&0&0&3&3&0&0&0\\
\addlinespace[2pt]
$uuuu$&0&0&0&0&0&0&0&0&0&0&0&0\\
$uuuv$&0&0&0&2&0&0&0&4&1&0&0&0\\
$uuvv$&0&0&0&2&2&2&0&4&4&4&3&3\\
\bottomrule
\end{tabular}
\caption{Weights at successive times. Compare consecutive columns
only within the same block.}
\label{tab:time}
\end{table}

For the expanded instructions see page~\pageref{sec:verify}.

\end{document}